\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.2in,top=.89in,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,graphicx,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Hearing a hyperbolic surface from one point},
 pdfsubject={Geodesic loops, joint heat returns and the cost of distinguishing subgroups}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\HH}{\mathbb H^2}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\sym}{\operatorname{Sym}_3(\R)}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\area}{\operatorname{area}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\thm}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\lem}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\prop}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\newcommand{\cor}[1]{\hyperref[#1]{Corollary~\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{18}{21}\selectfont\bfseries Hearing a hyperbolic surface from one point\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
An observer sends signals in every direction along geodesics at unit
speed and records only the distinct times at which they return.
We prove that on every closed orientable hyperbolic surface of
diameter \(D\), almost every observer can determine both the surface
and their location up to isometry from the list through time \(4D\).
The competing surface can have any genus or diameter. Yet on two
nonisometric surfaces of genus four we find points whose lists
agree forever, even with multiplicities.

What if we forget where each experiment began? We choose a point
uniformly by area and start several independent Brownian particles
there. For every choice of observation times, one per particle,
we know only the joint density of return to the starting point,
averaged over that point. We prove that among surfaces of genus
at most \(G\), the least number of particles per trial needed
to determine the surface in the worst case is asymptotic to
\(\sqrt{2\log_2 G}\). We obtain the same asymptotic for the
number of independent cycles needed in heat networks.
\end{abstract}

\section{Two ways to observe a return}\label{intro}

Imagine sending a pulse in every direction from where you stand.
You know that your world is a closed surface of constant curvature
\(-1\), but you have no map and do not even know how many handles
it has. You record only when a signal comes back. Two simultaneous
arrivals make one entry on your list. You cannot tell which way
either signal went. Can you recover the shape of your world and
locate yourself on it?

We take the signals to travel along geodesics at unit speed.
On a surface \(X\), write \(\LL_T(X,p)\) for the set of lengths in
\((0,T]\) of geodesic segments from \(p\) back to \(p\).
The direction of arrival need not agree with the direction of departure.
The list includes every winding, even if a shorter route exists.
It is finite for finite \(T\), and we assume exact times. We allow either orientation of an
isometry. Throughout, surfaces are closed, connected, orientable
and hyperbolic unless we explicitly use pieces with boundary.

\begin{theorem}[One observer]\label{point}
On every surface \(X\) of diameter \(D\) there is a set
\(E_X\) of Hausdorff dimension at most one with the following
property. For \(p\notin E_X\), let \(R\) be the distance from
\(p\) to a farthest point of \(X\). For every surface \(Y\)
and every \(q\in Y\),
\[
      \LL_{4R}(X,p)=\LL_{4R}(Y,q)
      \quad\Longrightarrow\quad (X,p)\cong(Y,q).
\]
Thus \(4D\) always suffices outside \(E_X\). No time bound
\(cD\) with \(c<2\) works uniformly.
\end{theorem}

The order of the quantifiers matters. You may announce your list
first. Someone else can then choose both a surface and a point to
imitate it. The exceptional set on your surface was fixed before
any of these choices. If an upper bound on \(D\) is known, it gives
a time horizon in advance. Whether the list itself tells the
observer when to stop is a separate question.

There really are locations at which no amount of waiting suffices.
In \sect{exception} we find points on the nonisometric genus-four
surfaces of Brooks and Tse \cite[\S3]{BT} at which even the
multiplicities of all returns agree. Their local heat kernels
agree at every time as well.

\subsection{What survives when the starting point is forgotten?}\label{experiment}

Choose a point uniformly by area. Start two independent Brownian
particles there. Check whether the first is back in a small disk
about the start after one second and the second after three seconds. Repeat, choosing a fresh common
starting point each time. The two outcomes can be correlated
even though the motions are independent given the starting point.
For instance, a point near a short closed geodesic can favor both
returns. Choosing the two starting points independently would
lose this information.

More precisely, use the heat kernel \(K_X\) of \(e^{-t\Delta_X}\)
for the nonnegative Laplacian, and write \(A_X=\area(X)\).
For \(j\) particles, the data are the functions
\begin{equation}\label{mom}
 R_j^X(t_1,\ldots,t_j)=\frac1{A_X}\int_X
        \prod_{i=1}^j K_X(t_i,p,p)\,dp,\qquad t_i>0.
\end{equation}
A particle has probability zero of being at one exact point.
So we check whether each particle, at its appointed time, is in the
disk of area \(a\) about the common start. Divide the probability
that all succeed by \(a^j\) and let \(a\) decrease to zero. Continuity
on the compact surface gives \eqref{mom}. This measures return at a
given time, regardless of any earlier visit.

One particle gives the heat trace divided by area. Its limit at
infinite time is \(1/A_X\), so this observation is equivalent to
the ordinary Laplace spectrum with multiplicities. Isospectral
surfaces show that one particle need not suffice. Let \(b(G)\) be
the least \(m\) such that equality of \eqref{mom} for \(1\le j\le m\)
at all positive time vectors implies isometry for surfaces of genus
at most \(G\). We count particles per trial, with access to the
exact functions.

\begin{theorem}[A fresh starting point]\label{particles}
As \(G\to\infty\),
\[
                 b(G)\sim\sqrt{2\log_2 G}.
\]
For every integer \(r\ge2\) there are two surfaces \(X,Y\) of the same genus
\(2^{r^2/2+O(r)}\) whose return densities agree for every \(j<r\)
and every choice of times, yet
\[
                 R_r^X(t,\ldots,t)>R_r^Y(t,\ldots,t)
\]
for every sufficiently small \(t>0\).
\end{theorem}

Gladden \cite[Theorem~1.1 and Corollary~1.2]{loops} gives families
with first separation at any prescribed order \(r\), using one
vector of times across the family. Over the field of four elements
his construction gives genus \(2^{2r^2+O(r)}\), already enough
for a lower bound of order \(\sqrt{\log G}\). We reduce the
coefficient of \(r^2\) in the base-two logarithm of the genus
from \(2\) to \(1/2\) and show that no smaller one is possible.
In our examples all \(r\) particles can be checked at the same
time. The universal upper bound uses the freedom to vary the
times independently. In \sect{graphs} we obtain the same leading
term for the number of cycles in a network of heat kernels.

\subsection{How the two arguments fit together}

On the universal covering plane a point has many copies.
A return is a geodesic from one copy to another.
For five carefully chosen transformations, the distances from
a moving point to its five images give coordinates for that
point in the plane. The difficulty is that nothing in the
observations identifies those five returns.

For one observer, consider a rival explanation of the list.
Look at all copies of the rival point within distance \(2D\)
of one lift. The distance between \emph{any two distinct}
copies in that disk is itself a return length, at most \(4D\).
The list supplies all the nonzero entries of a distance matrix,
with no indication of which entry belongs where. At a generic
starting point, the condition that these distances fit together
in the hyperbolic plane forces the matrix traces of the short
rival transformations into a countable field fixed by \(X\). This is what lets us handle all rivals
with a single exceptional set. Sections~\ref{coordinates}
and \ref{single} give the proof.

For a random starting point we recover a measure on tuples of
return lengths. Our five coordinates trace out a surface in
five-dimensional space as the point moves. Other tuples can
contribute positive mass to the same patch only when their five
transformations match by an isometry of the plane, allowing
inverses. We can count these matches and ask how often additional
loops close in the same match. The loops that close form a subgroup.

\paragraph{Why the square root, and why the factor two?}
Here is the group theorem behind the answer. Take two different
finite lists of subgroups of any group, ignoring order but counting
repetitions. For every choice of at most \(k\) elements, suppose
the two lists have equally many subgroups containing them all.
In \thm{mass} we prove that the combined size is at least
\[
       \prod_{i=0}^k(1+2^i)=2^{k(k+1)/2+O(1)}.
\]
This is sharp, already for binary vector spaces. In \sect{average}
we use a small fraction of the available particles to narrow the
lists to \(G^{1+o(1)}\) entries. Comparing the two sizes gives
the threshold \(k\sim\sqrt{2\log_2 G}\). The examples in
\sect{lower} realize the same quadratic exponent by using
upper triangular binary matrices.

\subsection{Relation to earlier work}\label{previous}

\paragraph{Location and shape.}
Wyman and Xi \cite[Theorem~1.3]{WX} ask whether one can hear
one's location on a given manifold. They obtain uniqueness at
every point for a residual set of smooth metrics on a closed
manifold of dimension at least two. On hyperbolic
surfaces, F.~Wang, Wyman and Xi \cite[Definition~2.1 and Lemma~4.2]{FW}
recover the lengths and multiplicities of geodesic loops from
pointwise spectral data. Fan, Kong and Xi
\cite[Theorems~1.2--1.3]{Fan} exhibit inequivalent points having
equal local spectra on a \emph{single} hyperbolic surface.
In our example even the underlying surfaces differ.
In the other direction, X.~Wang, Wyman and Xi
\cite[Problem~1 and Theorem~1]{XW} recover the metric on a given
smooth manifold under a simple-spectrum hypothesis from
point-indexed local spectral data. We fix an arbitrary hyperbolic metric, vary the
observer and discard multiplicities.

Gladden \cite[Appendix E, Proposition~8]{clock} proves a covering
result from containment of finite arrival data for almost every
\emph{pair} of source and receiver positions. The proof uses short
words and algebraic identities between unlabelled arrivals.
A set of full measure in the space of pairs may omit every pair
with coincident endpoints. For a single position we
exploit the factorization of a displacement quadratic and the
repetition of that same position at both ends of every path.

\paragraph{Forgetting the point.}
M\'emoli \cite[Remarks~4.7 and 8.4]{Memoli} considers the distribution
of the diagonal heat kernel at each time and its relation to the heat
trace. Our mixed moments use the same point at several times.
Assaad \cite[Corollary~5.8]{Assaad} and Gladden
\cite[Theorem~1]{planar} reconstruct geometry from families of heat
networks with no bound on the number of cycles. Our bound takes
advantage of constant negative curvature.

There is a close precedent for our use of a few displacements to
align two surfaces. The preprint by requirebuzz
\cite[Theorems~1--2, \S\S3 and 6]{laws} studies the joint law
of distances from a random center to independent random points,
and proves a pointed result from ball areas for each fixed pair
of surfaces. We use related ideas of algebraically generic points,
common coordinates and packing. In particular, we adapt the
concentration argument of \cite[\S3]{laws} to obtain the leading
constant. The data differ. Distances to
random endpoints involve shortest paths. A return includes paths
of every winding. For distance matrices the worst-case sample
size has logarithmic order in the genus bound
\cite[Theorem~1]{laws}, with the lower construction in
\cite[main theorem]{diderot}. Here the additional paths let us
test membership in subgroups, leading to a different order.

\section{Coordinates from five returns}\label{coordinates}

Write \(X=\Gamma\backslash\HH\), where \(\Gamma\) is a torsion-free
cocompact group of orientation-preserving isometries. We use the
upper half-plane. If \(x\) lies over \(p\), the positive return
lengths are exactly \(d(x,ax)\) for \(a\in\Gamma\setminus\{1\}\).
Each bounded interval contains only finitely many entries by
proper discontinuity. The elements \(a\) and \(a^{-1}\) always give
the same length.

Every nonidentity element is a hyperbolic translation. Two such
elements commute exactly when their axes agree. They cannot share
just one endpoint at infinity, since triangularizing about that
endpoint would give a nontrivial parabolic commutator. Also, a group
element preserving an axis cannot interchange its endpoints, since
an orientation-preserving isometry doing that has order two.

For the next two lemmas, suppose that we can follow a particular
loop as we move our starting point in the plane. Its length is
a function of two real coordinates. Passing to the hyperbolic
cosine of the length puts all these functions in a single space
of dimension six, however complicated the surface. The constant
function uses one of these dimensions.

\subsection{Why six numbers are enough}\label{basis}

Write \(z=u+iv\) and put
\[
 Z(z)=\frac1v(u^2+v^2,u,1)^{\mathsf T},\qquad
 B(X)=X_1X_3-X_2^2,\qquad Q(z)=Z(z)Z(z)^{\mathsf T}.
\]
In formulas involving \(B\), the letter \(X\) denotes a column of
three variables. The plane is the sheet \(B=1,\ X_3>0\). Its
distance is given by \(\cosh d(z,w)=B(Z(z),Z(w))\) with \(B(\ ,\ )\)
the polarization, normalized by \(B(X,X)=B(X)\).
Equivalently \(Z\) lists the entries of the positive definite
matrix \(\left(\begin{smallmatrix}X_1&X_2\\X_2&X_3\end{smallmatrix}\right)\)
of determinant one. A matrix \(a\) in \(\mathrm{SL}_2(\R)\) acts
on this matrix by congruence, as one checks from its fractional
linear action. In particular changes of coordinates on the plane
act linearly on \(Z\).

For a real two-by-two matrix \(a\) let
\[
 L_a(X)=a_{21}X_1+(a_{22}-a_{11})X_2-a_{12}X_3.
\]
For a determinant-one lift of a deck transformation, the upper
half-plane distance formula gives
\begin{align}
 f_a(z):=\cosh d(z,az)
 &=1+\frac{|a_{21}z^2+(a_{22}-a_{11})z-a_{12}|^2}{2v^2}\notag\\
 &=\frac{(\tr a)^2}{2}-1+\frac12 L_a(Z(z))^2 .\label{dist}
\end{align}
The lift's sign makes no difference. We regard \(f_a\) as the
homogeneous quadratic \(P_a=((\tr a)^2/2-1)B+L_a^2/2\) evaluated
on the sheet. Equivalently it is linear in the six entries of the
symmetric matrix \(Q\). The constant \(1\) corresponds to \(B\).
A homogeneous polynomial vanishing on a nonempty open patch of
the sheet vanishes identically, by scaling the patch into an open
cone.

Two facts about \eqref{dist} will be useful. Diagonalizing a
nonidentity \(a\) with eigenvalues \(\lambda,\lambda^{-1}\), up to
a common sign, gives
\begin{equation}\label{fact}
 P_a-B=\tfrac12(\lambda-\lambda^{-1})^2 X_1X_3
 \qquad\text{in the new coordinates}.
\end{equation}
Thus in any coordinates this is a product of two distinct linear
factors up to scale. Also, writing \(\ell_a\) for the translation
length and \(l_a\) for the axis, we have
\begin{equation}\label{axis}
 f_a(z)-1=(\cosh\ell_a-1)\cosh^2 d(z,l_a),\qquad
 \cosh\ell_a=\tfrac12(\tr a)^2-1 .
\end{equation}
Indeed for the vertical axis the squared hyperbolic cosine in
\eqref{axis} is \(1+u^2/v^2\). The minimum and the minimizing line
of \(f_a\) therefore determine \(a\) up to inversion.

\begin{lemma}[Five returns]\label{five}
If \(a,b\) do not commute, we can select three elements from
\begin{equation}\label{fivewords}
                         ab,\ ba,\ ab^{-1},\ b^{-1}a
\end{equation}
so that their functions \(f\) together with \(f_a,f_b,1\)
form a basis of the six-dimensional space of homogeneous quadratics
restricted to the sheet. In particular the
five nonconstant coordinates embed the plane in \(\R^5\).
\end{lemma}
\begin{proof}
The point of using short products is to recover the three mixed
terms of a quadratic. Put \(s=\tr a/2,\ t=\tr b/2\) and set
\[
          U=t L_a,\qquad V=s L_b,\qquad W=L_{(ab-ba)/2}.
\]
Here the products and subtraction use fixed matrix lifts.
Work in coordinates diagonalizing \(a\). The forms are nonzero
multiples of \(X_2,\ b_{21}X_1+(b_{22}-b_{11})X_2-b_{12}X_3,\)
and \(b_{21}X_1+b_{12}X_3\), respectively.
Both off-diagonal entries of \(b\) are nonzero. Hence the forms
are independent.

Subtracting scalar matrices does not change \(L\). Since the
anticommutator of two traceless two-by-two matrices is scalar
and \(b^{-1}=2tI-b\), the four forms in \eqref{fivewords} are
\[
                   U+V+W,\quad U+V-W,\quad U-V-W,\quad U-V+W .
\]
By \eqref{dist} the span under consideration contains \(U^2,V^2\)
and these four squares. Averaging the squares gives
\(U^2+V^2+W^2\). Taking signed averages gives \(2UV,2UW,2VW\).
Thus we have the entire space. The three quadratics \(B,U^2,V^2\)
are independent because \(B\) has rank three. Extend them to a
basis by three of the four products. The linear change of coordinates
can be undone. From \(Q\) recover \(Z\) by choosing \(Z_3>0\),
then \(z\) from \(Z\).
\end{proof}

We call any such ordered list of five transformations a
\emph{frame}. Write \(F_\alpha=(f_{\alpha_1},\ldots,f_{\alpha_5})\)
for the corresponding map. The group elements are used in the
proof only. The observer need not sort the measured numbers into
frames.

\subsection{When a change of coordinates is an isometry}\label{rigidity}

Both experiments lead to the following question. If we can read
six coordinates in two ways, could the resulting linear change
of variables deform the plane? The six entries of \(Q\) obey
quadratic equations expressing rank one. Preserving those
equations is a strong restriction.

\begin{lemma}\label{linear}
Let \(T:\sym\to\sym\) be linear and preserve the functional
\(b(M)=M_{13}-M_{22}\). Suppose the two-by-two minors of
\(T(XX^{\mathsf T})\) vanish identically, and \(TQ(z)\) is a
positive rank-one matrix for at least one \(z\). Either \(TQ\)
is constant on the sheet, or there is a unique \(h\in\Isom(\HH)\)
such that
\[
                         TQ(z)=Q(hz)\quad(z\in\HH).
\]
\end{lemma}
\begin{proof}
Write \(M(X)=T(XX^{\mathsf T})\), a symmetric matrix of quadratic
forms. Since \(b(M)=B(X)\), it has rank one over the rational
function field. Divide a nonzero column by the greatest common
divisor of its entries, obtaining a primitive vector \(v\)
of homogeneous polynomials of the same degree. Symmetry gives
\(M=c\,vv^{\mathsf T}\) over the field. In fact \(c\) is a
polynomial. An irreducible factor of a reduced denominator would
divide every \(v_i^2\), contradicting primitivity.

If \(v\) is constant, then \(c\,B(v)=B(X)\) gives the constant
case on the sheet. Otherwise degrees force \(v\) to be linear and
\(c\) constant. Positivity at one point makes \(c>0\).
Absorb its square root into \(v=AX\). Then \(B(AX)=B(X)\),
so \(A\) is invertible and preserves the Lorentz form. Choose
its sign to preserve the upper sheet. The distance formula shows
that it gives an isometry, unique since \(Q\) is injective.
\end{proof}

For later use, any polynomial identity in \(Z\) that holds on
a positive-area subset of the plane holds throughout the sheet.
Indeed, clearing powers of \(v\) in the upper half-plane reduces it
to an ordinary polynomial identity in \(u,v\). For homogeneous
identities we can then scale to the whole cone. Finally, if
\(f_a(z)=f_b(hz)\) identically for nonidentity translations and
an isometry \(h\), then \(hah^{-1}=b^{\pm1}\) by \eqref{axis}.

\section{A single point against all competitors}\label{single}

Fix the original surface
\(X=\Gamma\backslash\HH\) and let \(K\) consist of the real numbers
algebraic over the field generated over \(\Q\) by the entries of
determinant-one lifts of \(\Gamma\). It is countable and contains
every real number algebraic over it. Call a lift \(x=u+iv\)
\emph{generic} if \(u,v\) are algebraically independent over \(K\).
This condition is invariant under \(\Gamma\), since its coordinate
changes and their inverses are rational over \(K\).

The nongeneric points project to a set \(E_X\) of Hausdorff
dimension at most one. Indeed each nonzero polynomial cuts out
at most a curve in the plane, and there are only countably many
such polynomials over \(K\). For the dimension assertion one can
apply the implicit function theorem at regular zeros and bound
the remaining zeros by induction on degree using a nonzero
partial derivative. At a generic point one equality of homogeneous
polynomials of the same degree over \(K\) extends to an identity,
by the same clearing and scaling argument as above.

\subsection{What three powers tell us}\label{three}

A rival surface may have matrix entries unrelated to \(K\).
Even if we fix a chart on each surface, an exceptional set found
separately for each rival might cover our whole surface.
We will put the short translations of each rival into coordinates
over \(K\), using the return list alone. First consider how one
loop can reveal the trace of its transformation.

\begin{center}
\includegraphics[page=1,width=.94\linewidth]{diagram.pdf}
\end{center}
\noindent
The three arcs run from \(y=2+i\) to \(wy,w^2y,w^3y\) for the
dilation \(w:z\mapsto 2z\) of the upper half-plane.
All four points project to the same point of the quotient.
Following the first loop three times would usually produce corners.
The third arc instead goes directly to \(w^3y\). The equality
under the table illustrates the preliminary argument below.

\paragraph{A preliminary observation.}
Suppose \(x\) is generic. Let \(w\) be a hyperbolic translation
and \(y\) any point of the plane. If each of
\(d(y,w^j y)\), \(j=1,2,3\), is a return length at \(x\) for
\(\Gamma\), the trace of either lift of \(w\) belongs to \(K\).
Set \(A_j=f_{w^j}(y)-1\) and \(c=\cosh\ell_w\). The three
powers have the same axis, so the factor involving the distance
to the axis cancels in \eqref{axis}. Thus
\[
 \frac{A_2}{A_1}=2(c+1)=(\tr w)^2,\qquad
 \frac{A_3}{A_1}=(2c+1)^2,\qquad
 A_1A_3=(A_2-A_1)^2 .
\]
For each \(j\) take \(\gamma_j\in\Gamma\) realizing that length.
There is no assumption that the \(\gamma_j\) are powers of a
common element. Put \(P_j=P_{\gamma_j}-B\).
These quadratics over \(K\) take the values \(A_j\) at \(Z(x)\).
Genericity now gives
\[
                       P_1P_3=(P_2-P_1)^2
\]
as an identity of quartics. By \eqref{fact}, \(P_1\) is
square-free, so \(P_1\) divides \(P_2-P_1\). The two quadratics
\(P_1,P_2\) are therefore proportional, with ratio in \(K\)
by comparison of coefficients. This ratio is \((\tr w)^2\).

This explains why three powers are convenient. The first
two give the squared trace as a ratio. The third proves the ratio
is constant when the measurements are replaced by quadratics.
But for generators of displacement \(s\) we would need the
third power of a product, possibly as long as \(6s\). We next
show how to stop at \(2s\).

\subsection{All the distances between nearby copies}\label{gram}

Let \(y\) be a lift on the rival surface with group \(\Lambda\).
We know neither the group nor the point. The following argument
applies to \emph{each} explanation of the list. We can therefore
use the labels supplied by that explanation, even though the
observer sees none of them.

\begin{lemma}[Traces from two-letter words]\label{powers}
Let \(S\) consist of the nonidentity elements of \(\Lambda\)
moving \(y\) by at most \(s\). Suppose it contains at least two
inverse pairs. If every positive return at \(y\) through \(2s\)
occurs at the generic \(x\) on \(X\), then all elements of
\(S\) and their pairwise products have traces in \(K\), for
either choice of lift.
\end{lemma}
\begin{proof}
For each \(a\), the three points \(y,ay,a^{-1}y\) give
the first two powers for free. We will use a fourth point
\(by\) in place of the missing third power. All these points
are within distance \(s\) of \(y\). The distance from \(ay\) to \(by\)
is a displacement of \(a^{-1}b\) at \(y\), so every pairwise
distance occurs in the data, apart from zero. We use
the fact that the vectors \(Z(ay)\) live in just three
dimensions.

\paragraph{Replace each measured number by a quadratic.}
For this proof put \(H=B(X)\). For a distance \(d\) between
two of these points, represent \(\cosh d-1\) by a form
\(P_\gamma-H\) with that value at \(Z(x)\), where
\(\gamma\in\Gamma\). Use the zero form for zero distance.
Genericity makes the form unique. We need two facts about
these nonzero forms, which we call return forms.

\begin{itemize}
\item If \(A,D\) are nonproportional return forms, then
\(D\) is coprime to \(A(A+2H)\). By \eqref{fact}, the two
lines of each form are tangents to the projective conic \(H=0\)
at the two ends of its axis. Indeed these are \(X_1=0\) and
\(X_3=0\) in diagonal coordinates, and congruence carries the
two rank-one boundary directions to the fixed directions of the
translation. Equal axes give proportional forms by \eqref{axis}.
Distinct axes have disjoint endpoint sets. At either tangency
point of \(D\), therefore, \(H=0\) and \(A\ne0\). Neither line
of \(D\) divides \(A(A+2H)\).

\item Any three pairwise nonproportional return forms are linearly
independent. To see this, put \(\mathcal D=4\partial_1\partial_3-
\partial_2^2\). Direct differentiation gives \(\mathcal D H=6\)
and \(\mathcal D L_\gamma^2=-2((\tr\gamma)^2-4)\).
Thus the linear map
\[
             F\longmapsto \tfrac12 F-\tfrac14 H\mathcal D F
\]
takes \(L_\gamma^2\) to \(P_\gamma-H\). It is invertible, acting
by \(1/2\) on \(\ker\mathcal D\) and by \(-1\) on \(KH\).
Three pairwise nonproportional linear forms have independent
squares. In a relation, polarize on two vectors, each killing
one of the other two forms and neither killing the chosen form.
This isolates its coefficient.
\end{itemize}

\paragraph{Recover the trace of a single transformation.}
Form the Gram matrix of the vectors \(Z(y),Z(ay)\), \(a\in S\),
for the Lorentz pairing. Replace every entry \(\cosh d\) by
\(H\) plus its return form. Denote the resulting matrix by \(M\).
Every four-by-four minor vanishes identically. Moreover, for
any triples of indices \(I,J\),
\begin{equation}\label{gramdet}
       \det M_{I,I}\det M_{J,J}=(\det M_{I,J})^2 .
\end{equation}
Both claims hold at \(Z(x)\), the second by factoring the
three-by-three determinants through the coordinate matrices of
the triples. They extend by genericity and homogeneity.

Fix \(a\in S\). Write \(A,D\) for the forms of \(a,a^2\)
at \(y\). We want \(D\) proportional to \(A\), since their
ratio of values is \((\tr a)^2\). The determinant for
\(y,ay,a^{-1}y\) is
\begin{equation}\label{triple}
 \det\begin{pmatrix}H&H+A&H+A\\H+A&H&H+D\\H+A&H+D&H\end{pmatrix}
                 =D\{2A(A+2H)-HD\}.
\end{equation}
It is nonzero even modulo \(H\), since the rank-three form \(H\)
is irreducible and each return form splits. Thus this triple
is independent on evaluation, for every \(a\in S\), by genericity.

Suppose \(D\) is not proportional to \(A\). Each linear factor
of \(D\) occurs exactly once in \eqref{triple}, by coprimality.
Equation \eqref{gramdet} forces each factor to divide every
principal triple determinant, since the product there is a square.

Choose \(b\ne a^{\pm1}\) in \(S\). Write \(F\) for its form and
\(C,E\) for the forms of the distances from \(by\) to \(ay,a^{-1}y\),
respectively. We can arrange \(C\ne E\) by inverting \(b\)
if necessary. Otherwise \(Z(ay)-Z(a^{-1}y)\) would be orthogonal to
the independent triple for \(b\). Append \(by\) to the triple for
\(a\) and reduce its four-by-four determinant modulo \(D\). We get
\[
 0\equiv\det\begin{pmatrix}
 H&H+A&H+A&H+F\\ H+A&H&H&H+C\\
 H+A&H&H&H+E\\ H+F&H+C&H+E&H
 \end{pmatrix}
       =(C-E)^2 A(A+2H)\pmod D .
\]
Hence \(D\mid C-E\), by square-freeness and coprimality.
The difference is a nonzero scalar multiple of \(D\). If \(C,E\) were nonproportional, this would be a dependence
among three pairwise nonproportional return forms. Thus
\(C,E\) are both multiples of \(D\). Neither vanishes.
Now the triple for \(y,ay,by\) has determinant
\(-H(A-F)^2\) modulo \(D\). Since \(D\) divides it, \(D\mid A-F\).
The same independence and \(A\) nonproportional to \(D\) give \(A=F\).

This would put \(ay,a^{-1}y,by\) at the same distance from \(y\).
Project their three vectors orthogonally onto \(Z(y)^\perp\),
with the negative pairing as Euclidean metric. Their components
along \(Z(y)\) all equal \(1+A\) on evaluation. The projections
therefore lie on a circle of squared radius \(A(A+2)\) and
have squared chord lengths \(2D,2C,2E\), evaluated at \(Z(x)\).
They are distinct, so form a nondegenerate triangle. Its squared
circumradius is a constant in \(K\) times the value of \(D\),
since dividing all sides by \(\sqrt{D}\) on evaluation gives a
triangle with side lengths in \(K\) and hence circumradius in \(K\). Homogenizing gives \(A(A+2H)=cHD\) identically,
impossible modulo \(H\). This proves the proportionality, and
both signs of the trace lie in \(K\).

\paragraph{Recover product traces without squaring a product.}
For \(a,b\in S\) write \(p=\tr a/2,\ q=\tr b/2\), both in
\(K^\times\). The four words in \eqref{fivewords} measure
all four distances between the two inverse pairs. Denote their
values of \(\cosh d-1\), in the order shown, by \(g_1,\ldots,g_4\).
Write \(A,F\) for the corresponding values for \(a,b\).

Move \(y\) to \(i\) and write the lifts as
\[
 a=\begin{pmatrix}p+u&v-x'\\v+x'&p-u\end{pmatrix},\qquad
 b=\begin{pmatrix}q+w&z-y'\\z+y'&q-w\end{pmatrix}.
\]
Set \(W=4x'y'\) and \(C=4(uw+vz)\). Thus
\(C-W=2(\tr(ab)-2pq)\). We know neither \(W\) nor \(C\)
in advance. The following identities give \(C\) directly and
recover \(W\) through its product with \(C\).
\begin{align}
 4pq C &= g_1+g_2-g_3-g_4,\notag\\
 WC &=4(A+F+AF)-\sum_i g_i,\label{fourproducts}\\
 W^2&=(2A+4-4p^2)(2F+4-4q^2).\notag
\end{align}
To check this, the matrix for \(ai\) is \(aa^{\mathsf T}\).
Write it as \((1+A)I+\left(\begin{smallmatrix}l&m\\m&-l\end{smallmatrix}\right)\).
Its pair \((l,m)\) is \(v_a=2(pu-x'v,pv+x'u)\). Change \(p\)
to \(-p\) for \(v_{a^{-1}}\), and use the analogous pairs for
\(b,b^{-1}\). The Lorentz pairing gives
\(g_1=A+F+AF-v_{a^{-1}}\cdot v_b\), since \(ab\) measures
the distance from \(a^{-1}i\) to \(bi\). For \(g_2,g_3,g_4\)
the respective pairs of indices are \((a,b^{-1})\),
\((a^{-1},b^{-1})\) and \((a,b)\). Adding and subtracting
the four dot products gives the first two lines. The last follows from \(A=2(u^2+v^2)\),
\(p^2+x'^2-u^2-v^2=1\) and the analogous formulas for \(b\).

Now let \(A,F,g_i\) denote the matching forms, allowing zero for
identity products. The first line gives a quadratic \(C\) over \(K\).
Homogenize the next two right sides to obtain
\[
 J=4(HA+HF+AF)-H\sum_i g_i,\qquad
 M_0=(2A+(4-4p^2)H)(2F+(4-4q^2)H).
\]
At \(Z(x)\) they equal \(WC,W^2\), so \(J^2=C^2 M_0\) identically.
Modulo \(H\), both \(J\) and \(M_0\) reduce to \(4AF\ne0\).
In particular \(C\) is nonzero, also on evaluation. The rational
function \(J/C\) is a quadratic polynomial \(\widetilde W\)
by unique factorization, since its square is \(M_0\).
Then
\[
       \widetilde W C=J\equiv M_0=\widetilde W^2\pmod H.
\]
Cancel \(\widetilde W\) modulo \(H\). This makes
\(C-\widetilde W\) a scalar multiple of \(H\) over \(K\).
At \(Z(x)\) it equals \(2(\tr(ab)-2pq)\), proving the claim.
\end{proof}

\subsection{Putting the short transformations in one coordinate system}

\begin{lemma}\label{field}
Let \(S\) be a finite set of nonidentity elements of a surface
group acting on the plane. Suppose two do not commute, and all
traces of elements of \(S\) and of their pairwise products are
in \(K\). After one conjugation in \(\mathrm{PSL}_2(\R)\) every
element of \(S\) has a lift with entries in \(K\).
\end{lemma}
\begin{proof}
Choose noncommuting \(a,b\in S\) and diagonalize \(a\).
Its eigenvalues lie in \(K\). For each \(w\in S\) the traces
of \(w,aw\) determine the diagonal entries by a nonsingular
two-by-two system over \(K\). Both off-diagonal entries of \(b\)
are nonzero. By conjugating with a real diagonal matrix we may
make \(b_{12}=\pm1\), whereupon \(\det b=1\) gives \(b_{21}\in K\).

For any remaining \(w\), write \(s=w_{12},t=w_{21}\). The
determinant of \(w\) and the trace of \(bw\) give
\[
                    st\in K,\qquad b_{21}s+b_{12}t\in K.
\]
The two summands on the right have known sum and product in \(K\).
They are real and hence in \(K\), giving \(s,t\in K\).
\end{proof}

We also need a length bound for generators. Put
\(R_X(p)=\max_{z\in X}d(p,z)\). The orbit of a lift \(x\) of
\(p\) covers the plane by closed disks of radius \(R=R_X(p)\).
The open disks of radius \(R+\varepsilon\) therefore have
connected intersection graph. Following adjacent disks from
\(x\) to \(\gamma x\) expresses \(\gamma\) as a product of
elements moving \(x\) by less than \(2R+2\varepsilon\).
There are only finitely many displacements up to \(2R+1\).
Thus we can choose \(\varepsilon>0\) so the generators move
\(x\) by at most \(2R\).

\begin{proposition}[Matching a short set]\label{match}
Let \(x\) be generic for \(\Gamma\), and let \(y\) lie over a
point of \(Y=\Lambda\backslash\HH\). Write \(S\) for the nonidentity
elements of \(\Lambda\) moving \(y\) by at most \(s>0\). Assume \(S\)
contains a noncommuting pair and every return at \(y\) of length at
most \(2s\) occurs at \(x\). Then some plane isometry \(h\) sends
\(x\) to \(y\) and satisfies \(h^{-1}Sh\subset\Gamma\).
\end{proposition}
\begin{proof}
The noncommuting pair gives two inverse pairs. Thus
\lem{powers} puts the required traces in \(K\). Use \lem{field}, moving \(y\) along with the
conjugation. We undo this coordinate change at the end.

Form a frame \(\delta\) from two noncommuting members of \(S\)
by \lem{five}. For each of its five entries choose a matching
transformation \(\gamma_i\in\Gamma\) at \(x\).
Write \(C_\delta\) for the linear map from \(\sym\) to \(\R^6\)
defined by the six coordinates \(b,P_{\delta_1},\ldots,P_{\delta_5}\),
viewing a quadratic as a linear functional on symmetric matrices.
Thus \(C_\delta Q(z)=(1,F_\delta(z))\). Define \(C_\gamma\)
in the same way. Only \(C_\delta\) needs to be invertible.
The map \(T=C_\delta^{-1}C_\gamma\) preserves \(b\), has
coefficients in \(K\), and satisfies \(TQ(x)=Q(y)\).

All two-by-two minors now vanish identically by genericity.
The constant alternative in \lem{linear} would make every
\(f_{\gamma_i}\) constant, which is impossible for a positive
return. Therefore \(TQ(z)=Q(hz)\) for an isometry \(h\) with
\(hx=y\). For \emph{any} \(w\in S\), match its length at \(y\)
with that of some \(a\in\Gamma\) at \(x\). The two linear forms
\(P_w T\) and \(P_a\) agree at \(Q(x)\). Both are over \(K\),
so they agree identically. The axis argument gives
\(h^{-1}wh=a^{\pm1}\).
\end{proof}

This also yields a one-sided statement. If every return on \(Y\)
through \(4R_Y(q)\) occurs at the generic point on \(X\),
there is a finite Riemannian covering \(Y\to X\) carrying the
given points to each other. Indeed take \(s=2R_Y(q)\) in
\prop{match} and use generation. Conversely a pointed covering
preserves all returns in this direction.

\subsection{Why the diameter of the unknown rival does not matter}

\begin{proof}[Proof of the uniqueness assertion of \thm{point}]
Take \(s=2R\) with \(R=R_X(p)\), using only the original surface.
The transformations moving \(x\) by at most \(s\) generate
\(\Gamma\), hence include two noncommuting elements \(a,b\).
The values \(1,f_a(x),f_b(x)\) are independent over \(K\).
Indeed a relation would extend to the sheet, contradicting
\lem{five}.

On the competing surface let \(S\) be as in \prop{match}.
The two distinct lengths just found give at least two inverse
pairs in \(S\). By \lem{powers} all their traces, and those of
every element of \(S\), belong to \(K\). If all these elements
commuted, they would share an axis. By \eqref{axis} their values at
\(y\), together with \(1\), would span at most two dimensions over
\(K\), contradicting equality of the lists through \(s\).

Apply \prop{match}, since \(2s=4R\). For each element of \(\Gamma\) with positive displacement at
most \(s\), equality of the lists supplies a match in \(S\).
The last step of the proof of \prop{match} works for every
matched pair with the same \(h\), in either direction. Thus
\(h^{-1}Sh\) is exactly the inverse-closed set of nonidentity
elements moving \(x\) by at most \(s\). In particular
\(h\Gamma h^{-1}\subseteq\Lambda\).
The orbit of \(y\) under this subgroup already covers the plane
by disks of radius \(R\). The same is true for the larger group.
The disk argument therefore shows that \(S\) generates \(\Lambda\),
giving equality and the required pointed isometry.
\end{proof}

\subsection{How long can a change remain out of reach?}\label{horizon}

\begin{proof}[Proof of the time lower bound in \thm{point}]
Join two fixed one-holed tori by a chain of \(n\) copies of one
fixed genus-one piece with two boundary curves. Use geodesic
boundaries of length one throughout. These pieces and the
variations below can be made by gluing hyperbolic pairs of pants
with prescribed positive cuff lengths \cite[\S3]{Stroh}.
Let \(\delta>0\) be the minimum distance between the two boundaries
of the repeated piece. Align the endpoints of minimizing segments
at each join. All points lie within bounded distance of the
resulting path of length \(n\delta\). Thus the diameter \(D_n\)
is between \(n\delta\) and \(n\delta+O(1)\).

Change the far torus while keeping its boundary length. Give an
internal cuff a length outside the countable union of the closed
geodesic length sets of all the first surfaces. This makes each
new surface nonisometric to the old one. From any interior point
of the near torus a return visiting the changed region has length
at least \(2n\delta\). All shorter returns agree, since the entire
segment lies in the common region. For every \(c<2\) and all
large \(n\) we have \(cD_n<2n\delta\). The near torus has positive
area, so an exceptional set of dimension one cannot absorb it.
\end{proof}

\section{Heat returns and exceptional points}\label{heat}

\subsection{Undoing the heat kernel}\label{inversion}

We now connect the two experiments. For a lift \(x\) of \(p\)
form the counting measure
\[
               \sigma_p=\sum_{\gamma\in\Gamma}
                         \delta_{f_\gamma(x)}\quad\text{on }[1,\infty).
\]
It includes the identity and counts both orientations. Changing
the lift merely permutes the summands. The measure we shall need
is
\begin{equation}\label{measure}
              \nu_j^X=\frac{1}{A_X}\int_X\sigma_p^{\otimes j}\,dp .
\end{equation}
For example, \(\nu_2^X(I\times J)\) averages the product of
the two counts at the same point. The two group elements in
a pair may coincide. These measures are locally finite since
the number of orbit points in a disk of radius \(u\) is
\(O_X(e^u)\), uniformly in the center over the surface. To see
this, pack disjoint disks of radius smaller than the minimum
injectivity radius around the orbit points.

\begin{lemma}\label{undo}
Knowing \(R_j^X\) on \((0,\infty)^j\) determines \(\nu_j^X\).
Knowing \(K_X(t,p,p)\) at one point for all \(t>0\) determines
\(\sigma_p\).
\end{lemma}
\begin{proof}
Write \(p_t(s)\) for the plane heat kernel at distance \(s\).
Summing over lifts of the endpoint gives
\begin{equation}\label{periodize}
 K_X(t,p,p)=\sum_{\gamma\in\Gamma}p_t(d(x,\gamma x)).
\end{equation}
Indeed projection of the plane heat process gives the surface
heat process, and summing its endpoint densities gives this
formula. Local uniform convergence follows from the disk count
and the Gaussian bound below. The same argument works for
different endpoints or any finite Riemannian covering.

Grigor'yan and Noguchi \cite[(1.7) and p.~644]{GN} give the
plane kernel and attribute the formula to McKean \cite{McKean}. With \(z=\cosh s\),
\begin{equation}\label{plane}
 p_t(s)=c(t)\int_s^\infty
       \frac{u\,e^{-u^2/(4t)}}{\sqrt{\cosh u-z}}\,du,\qquad
 c(t)=\frac{\sqrt{2}\,e^{-t/4}}{(4\pi t)^{3/2}} .
\end{equation}
This formula averages the displacement measure twice. The
exponential factor can be removed by uniqueness of a Laplace
transform. The remaining square-root kernel becomes a constant
when applied twice.

Indeed take \(\nu=\nu_j^X\), or \(\nu=\sigma_p\) with \(j=1\)
for the pointwise assertion. By \eqref{periodize} the observation is
\[
         \int \prod_i p_{t_i}(\operatorname{arcosh}z_i)\,d\nu(z).
\]
For \(y_i>1\) set
\[
 D_\nu(y)=\int_{\{z_i<y_i\ \forall i\}}
              \prod_i(y_i-z_i)^{-1/2}\,d\nu(z).
\]
By Tonelli and \(v_i=u_i^2\), dividing the observations by
\(\prod_i(c(t_i)/2)\) gives the Laplace transform of
\[
           D_\nu\bigl((\cosh\sqrt{v_i})_i\bigr)\,d\mathbf v
\]
at the arguments \(1/(4t_i)\). These transforms are finite
on the positive orthant. They determine the measure. Multiply
by \(e^{-\sum v_i}\) and push forward by \(v_i\mapsto e^{-v_i}\)
to get a finite measure on the cube with all its polynomial
moments known. Polynomial approximation gives uniqueness.
Changing back to \(y_i=\cosh\sqrt{v_i}\) therefore determines
\(D_\nu\) almost everywhere. Finally, for \(b_i>1\),
\[
 \int_{\{1<y_i<b_i\ \forall i\}} D_\nu(y)
                   \prod_i (b_i-y_i)^{-1/2}\,d\mathbf y
       =\pi^j\nu\left(\prod_i[1,b_i)\right).
\]
Each inner integral from \(z_i\) to \(b_i\) is the beta
integral with parameters \(1/2,1/2\). This also recovers atoms
with \(z_i=1\).
\end{proof}

The pointwise conclusion is the heat version of
\cite[Lemma~4.2]{FW}. Together with \thm{point} it shows that
the full local heat profile at almost any one point determines
the pointed surface, against arbitrary competitors.

We record the estimates used here and later. For \(0<t\le1\),
\begin{equation}\label{gauss}
 p_t(s)\le C t^{-1}e^{-s^2/(4t)},\qquad
 p_t(s)\ge c_L t^{-1}e^{-s^2/(4t)}\quad(0\le s\le L).
\end{equation}
In \eqref{plane} put \(v=u^2-s^2\). Then
\(\cosh u-\cosh s\ge v/2\), by the power series, and
\(\cosh u-\cosh s\le C_Lv\) for \(s\le L,\ 0\le v\le1\)
by bounded differentiation in \(u^2\). Integrate over
\(v\ge0\) for the upper bound and \(0\le v\le t\) for the
lower. The upper estimate also holds at any fixed positive time.

\subsection{A small-displacement estimate}\label{small}

We shall need to control short curves in the example and later
count possible alignments of two surfaces. Here is the elementary
surface version of the Margulis lemma. Compare the short commutator
argument of \cite[Lemma~4]{laws}.

\begin{lemma}\label{margulis}
There is an absolute \(\eta>0\) such that elements of a surface
group moving the same point by less than \(\eta\) commute.
\end{lemma}
\begin{proof}
Move the point to \(i\) and choose positive-trace lifts \(a\).
In Frobenius norm,
\[
 \|a-I\|^2=2\cosh d(i,ai)-2\tr a+2
              \le 2(\cosh d(i,ai)-1).
\]
For \(a,b\) sufficiently close to \(I\), writing the commutator
minus \(I\) as \((ab-ba)a^{-1}b^{-1}\) and bounding both inverse
operator norms by \(\sqrt2\) gives
\(\|[a,b]-I\|\le4\|a-I\|\|b-I\|\). Choose \(\eta\) so this
contracts the distance of \(b\) to \(I\) by at least a factor
of two. Iteration with fixed \(a\) reaches the identity by
discreteness. If \([a,b]\) commutes with nontrivial \(a\),
then \(bab^{-1}=[a,b]^{-1}a\) has the axis of \(a\), so \(b\)
preserves that axis and commutes with \(a\). Work backwards.
\end{proof}

\subsection{When even unlimited observation fails}\label{exception}

\begin{proposition}\label{bad}
Two nonisometric isospectral surfaces of genus four have
points with identical diagonal heat kernels for every positive
time and identical return lengths with multiplicity.
\end{proposition}

The surfaces are due to Brooks and Tse \cite[\S3]{BT}.
The useful points are the unique ones over the cone of order
seven. We explain why this gives a local identity and give a
metric test for nonisometry that is independent of the gluing
diagrams corrected in \cite{BTfix}. Compare the distinguished
points of the homophonic planar domains of Buser, Conway, Doyle
and Semmler \cite{BCDS} and the pointwise averaging of
Fan, Kong and Xi \cite[Theorems~1.2--1.3]{Fan}.

\begin{proof}
Suppose a finite group \(P\) acts isometrically on a surface \(Z\)
and \(U\le P\) acts freely. If the stabilizer \(C=P_z\) acts
transitively on \(P/U\), then \(P=CU=UC\). In particular
\(Uz=Pz\), so the sum over lifts gives
\[
        K_{Z/U}(t,[z],[z])=\sum_{w\in Pz}K_Z(t,z,w).
\]
The right side is independent of \(U\) under the stated hypotheses. This explains why two
quotients can sound identical at a point without any global
spectral assumption.

\paragraph{The covers.}
Take \(P=\mathrm{GL}_3(\F_2)\), acting on the seven nonzero
vectors and on the seven nonzero covectors. In each action use
a point stabilizer for \(U\). Both have order \(24\).
The permutation characters agree since \(g-I\) and
\(g^{-\mathsf T}-I\) have the same rank.

Use a hyperbolic torus with one cone of angle \(2\pi/7\).
Send two generators \(a,b\) crossing once on the punctured
torus to the matrices of Brooks and Tse \cite[Lemma~3]{BT},
\[
 A=\begin{pmatrix}0&1&1\\0&1&0\\1&0&0\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0&0\\0&0&1\\0&1&1\end{pmatrix}.
\]
They generate \(P\), and their commutator acts as a seven-cycle
in both actions. Indeed \(ABA^{-1}B^{-1}\) has characteristic
polynomial \(x^3+x^2+1\), irreducible over \(\F_2\). It acts
as multiplication by a generator of \(\F_8^\times\), so has
order seven and no nonzero fixed vector. The two generators have orders four
and three, so their group has order divisible by \(84\).
Index two in \(P\) is impossible since the elementary row
additions generate \(P\) and each is a commutator
\([I+E_{ij},I+E_{jk}]=I+E_{ik}\) for distinct indices.

The monodromy around the cone is the commutator up to conjugation
and inversion. The regular cover therefore fills to a smooth
surface \(Z\). Its only nontrivial stabilizers have order seven,
so both subgroups \(U\) act freely. Each degree-seven quotient
over the torus has just one ramification point, of local degree
seven. Its Euler characteristic is \(-6\), hence its genus is
four. The stabilizer at a cone lift is transitive in both actions,
giving the local identity above. Apply \lem{undo} for the return
multiplicities.

For global isospectrality integrate
\(\sum_{u\in U}K_Z(t,z,uz)\) over \(Z\) and divide by \(24\).
The integral for each element depends only on its conjugacy
class. The number of fixed cosets of \(g\) is
\(|C_P(g)|\,|g^P\cap U|/|U|\), with \(C_P(g)\) the centralizer
and \(g^P\) the conjugacy class. Thus equality of characters
gives equality of heat traces. This is Sunada averaging
\cite{Sunada,cover}. Only the quotient subgroups need act freely.

\paragraph{A metric that distinguishes the quotients.}
Choose \(l>0\) with \(96l<\eta\) from \lem{margulis}.
Use a pair of pants with two geodesic boundaries of length \(l\)
and one cone of angle \(2\pi/7\). Glue the two circles to make
\(a\), matching the feet of their shortest perpendicular so that
it closes smoothly to \(b\). Cutting along these two curves gives
a disk containing the cone, as required for the generators.

Here are the construction and uniqueness of that perpendicular.
Take a pentagon with base of length \(d=2s\). The two sides
meeting the base each have length \(t=l/2\). The angle opposite
the base is \(\pi/7\) and the other four are right angles. In hyperboloid coordinates of signature
\((-++)\), use base endpoints \((\cosh s,\pm\sinh s,0)\).
Go distance \(t\) along the positive third-coordinate
perpendiculars. The unit tangents there are normals to the next
two edges,
\[
           (\cosh s\sinh t,\ \pm\sinh s\sinh t,\ \cosh t).
\]
Choose \(\sinh s\sinh t=\cos(\pi/14)\). The normals have inner
product \(-\cos(\pi/7)\), and the inward edges meet at
\((\cosh h,0,\sinh h)\) with \(\tanh h=\cosh s\tanh t<1\).
This gives the desired convex pentagon. Double across the base
and the two edges incident to the acute angle. Folding the result
back onto one pentagon cannot increase the length of a path,
since the two halves map isometrically and agree on the seams. Between the two \(t\)-sides the unique shortest path is
the common perpendicular, the base. This base has only one
preimage in the double, so the shortest joining arc is unique.

In either quotient the lifts of \(a\) are exactly the primitive
closed geodesics of length at most \(4l\). Indeed \(A\) has
cycles of lengths \(1,2,4\) in both actions. Any such short
geodesic lifts after at most \(24\) turns to a geodesic on \(Z\)
of length at most \(96l\). Its translates and the lifts of
\(a\) there have length below \(\eta\). Their images are simple
and pairwise disjoint or equal by \lem{margulis}, applied at
any putative transverse intersection, including a self-crossing.
A passage through a cone lift would yield such a crossing by
rotation of order seven. Thus the image downstairs is an embedded
geodesic in the regular part, possibly traversed several times.
If different from \(a\), it is disjoint from \(a\). In the cut
pants it would bound a disk with zero or one cone or cobound an
ordinary annulus with a boundary circle. Gauss--Bonnet excludes
all these possibilities.

Now minimize length among closed geodesics crossing this intrinsic
union transversely exactly once per circuit. Cutting at the crossing
projects the circuit to an arc between the two different boundaries,
of length at least \(d\), with equality only over \(b\).
In each action \(B\) has a unique fixed sheet, \(e_1\) or its
dual. Thus a unique unoriented geodesic attains the minimum.
Its crossing lies on a curve of length \(2l\) in the vector
action and \(4l\) in the covector action. Indeed \(A\) interchanges \(e_1\)
and \(e_3\), while \((A^{-\mathsf T})^2\) moves the first covector.
The crossing periods are thus two and four.
No isometry can preserve this configuration between the surfaces.
\end{proof}

\section{How many subgroups can hide a difference?}\label{subgroups}

In the second experiment we shall have a finite list of possible
ways to place one surface over another. A test asks whether a
particular loop closes in a placement. The loops that close form a
subgroup. We need to know how long two lists of subgroups can be
different yet look identical to every short tuple of tests.

For a finitely supported integral function \(w\) on the subgroups of
a group \(P\), put
\[
  m_w(x_1,\ldots,x_j)=
      \sum_{H\ \supseteq\ \{x_1,\ldots,x_j\}}w(H),\qquad
  \|w\|_1=\sum_H |w(H)| .
\]
The empty tuple tests the sum of all weights. Positive and negative
weights count occurrences on the two lists after cancellation.
For example, in \(\F_2^2\) compare the three lines with one copy
of the whole plane and two copies of the zero subgroup. Both lists
have three members, every nonzero vector belongs to one member
of each list, but a basis lies in a common member only on the
second list.

\begin{theorem}[Subgroup tests]\label{mass}
Let \(k\ge0\) be an integer and \(w\ne0\). If \(m_w=0\) on every tuple of length
at most \(k\), including the empty one, then
\[
              \|w\|_1\ \ge\ P_{k+1},\qquad
              P_d:=\prod_{i=0}^{d-1}(1+2^i).
\]
Equality is possible on the additive group of \(\F_2^{k+1}\).

For every finite group \(U\) the sum of
absolute subgroup M\"obius coefficients \(\sum_{H\le U}|\mu(H,U)|\)
is at least \(P_{d(U)}\), where \(d(U)\) is the minimum number
of generators. For \(d(U)\ge2\) equality in this last bound holds
exactly for \(2\)-groups.
\end{theorem}

For vector spaces, Krotov \cite[Theorem~1]{Krotov} obtains this
product at \(q=2\) for a different extremal problem, with two
collections of subspaces of a common dimension and equal
incidences on test subspaces. Gladden \cite[Theorem~7.1]{loops}
uses subgroup marks to bound the degree of two transitive
permutation representations with \(p\)-group stabilizers.
His extra divisibility factor for these actions is not assumed
here. The lists in our application may include infinite groups
and need not arise from one finite group action.

\subsection{Reduction to a finite lattice}

\begin{proof}[First step of the proof of \thm{mass}]
For \(k=0\) the two signs already require mass at least two.
For \(k\ge1\) choose an inclusion-maximal subgroup \(A\) in the
support. Replace each \(H\) by \(H\cap A\) and combine weights.
This restricts the tests to \(A\), cannot increase absolute mass
and leaves a nonzero weight on \(A\) itself.

Take a normal subgroup \(C\) of finite index in \(A\) contained
in every finite-index member of the new support. Intersect their
cores, the kernels of the actions of \(A\) on the respective
coset sets. Keep just those finite-index members and pass to
\(A/C\). To justify discarding the others, prescribe any nonempty
tuple in the quotient. Choose the first lift to avoid all
infinite-index members. This is possible because each such member
cuts the specified coset of \(C\) in the empty set or a translate
of an infinite-index subgroup of \(C\). A finite union of such
cosets cannot cover \(C\), by B.~H.~Neumann's coset covering
lemma \cite{Neumann,coset,Neumann2}. Thus the original test on the lifts
gives the desired quotient test. Testing the identity in the
quotient also restores the empty test.

In the resulting finite group choose an inclusion-minimal
subgroup \(U\) for which \(a=\sum_{H\ge U}w(H)\ne0\).
The whole group is a candidate. The least size \(d(U)\) of a
generating set for \(U\) must exceed \(k\). Intersect once more,
this time with \(U\). The sum of the resulting weights above
\(T\le U\) is zero for \(T<U\) and \(a\) for \(T=U\).
By M\"obius inversion the weight at \(H\le U\) is \(a\mu(H,U)\),
where
\begin{equation}\label{mu}
            \sum_{H\ge T}\mu(H,U)={\bf1}_{T=U}.
\end{equation}
Since \(|a|\ge1\), it remains to prove
\[
           M(U):=\sum_{H\le U}|\mu(H,U)|\ \ge\ P_{d(U)} .
\]
\renewcommand{\qedsymbol}{}\end{proof}

\subsection{The cost of losing a generator}\label{generation}

The probability that a random tuple generates \(U\) factors
over a normal subgroup. We use the Hall and Gasch\"utz formulas
\cite{Hall,Gas}, in the form of Brown \cite[\S2, (2)--(7)]{Brown}
and Detomi--Lucchini \cite[(1.1)]{Detomi}. The important detail is
to keep track of \emph{which subgroup} the tuple generates modulo
the normal subgroup. Summing at the outset over all subgroups of
a given index could cancel the terms whose absolute sizes we need.

\begin{lemma}\label{cost}
Let \(N\ne1\) be normal in a finite group \(U\), \(d=d(U)\)
and \(e=d(U/N)\). If \(e<d\) and every proper subgroup of \(N\)
has index at least \(m\ge2\), then
\[
                   M(U)\ge (1+m^{d-1})M(U/N).
\]
\end{lemma}
\begin{proof}
Lift a fixed generating tuple of length \(s=d-1\) of \(U/N\),
padding with identities if needed. Choose the lifts independently
and uniformly. No lift generates \(U\). By \eqref{mu}, the indicator
of generation is the sum of \(\mu(H,U)\) over the subgroups
containing the whole tuple. Only \(H\) with \(HN=U\) can contain
it. Such an \(H\) meets each coset in \(|H\cap N|\) elements.
Averaging therefore gives
\begin{equation}\label{zero}
        \sum_{HN=U}\mu(H,U)[N:N\cap H]^{-s}=0 .
\end{equation}
For \(s=0\) the quotient is trivial and the formula is still valid.

Write \([K]\) for a formal symbol attached to each subgroup.
We use the identity
\begin{equation}\label{refine}
 \sum_{K\le U}\mu(K,U)[K]=
 \sum_{\substack{H\le U,\ HN=U\\ N\le D\le U}}
             \mu(H,U)\mu(D,U)[H\cap D].
\end{equation}
Sum coefficients on both sides over subgroups containing \(T\).
On the right the sum over \(D\ge TN\) is zero unless \(TN=U\).
In that case all \(H\ge T\) satisfy \(HN=U\), and their sum is
\({\bf1}_{T=U}\). This proves \eqref{refine} by inversion.

For \(K=H\cap D\) on the right, \(KN=D\) and \(K\cap N=H\cap N\).
Indeed every element of \(D\) is a product \(hn\) with \(h\in H\)
and \(n\in N\subset D\), so \(h\in H\cap D\).
Fix \(D\ge N\) and use \eqref{zero} in this part of \eqref{refine}.
We obtain
\[
          \sum_{KN=D}\mu(K,U)[N:N\cap K]^{-s}=0.
\]
The term \(K=D\) is \(\mu(D,U)\). For every other \(K\) the
factor multiplying \(\mu(K,U)\) is at most \(m^{-s}\). The
absolute mass in this part is thus at least
\((1+m^s)|\mu(D,U)|\). Sum over \(D\). The parts are disjoint,
and the interval of subgroups containing \(N\) is the subgroup
lattice of \(U/N\).
\end{proof}

\begin{proof}[Completion of the proof of \thm{mass}]
Induct on \(|U|\), starting with \(P_0=1\). Choose a minimal
nontrivial normal subgroup \(N\). If \(e=d\), retain just the
terms above \(N\) to get \(M(U)\ge M(U/N)\). When \(e=d-1\),
\lem{cost} with \(m=2\) gives the required factor \(1+2^{d-1}\).

For clarity, the remaining case uses the classification of finite
simple groups through their two-generation theorem
\cite[Theorem~2.1]{Burness}. A nonabelian minimal normal subgroup is a
product of isomorphic simple groups transitively permuted by
conjugation.
Indeed, take a minimal nontrivial normal subgroup of \(N\) and
its \(U\)-conjugates. Distinct ones commute, their product is \(N\),
and a minimal subcollection generating that product is a direct
product. Each chosen factor is now simple, since its normal
subgroups are normal in \(N\). All the conjugates occur, as an
omitted one would centralize the nonabelian group \(N\) while
being one of its nonabelian subgroups.

If \(N\) is abelian, lifts of \(e\) generators together with one
nonidentity element of \(N\) generate \(U\). Indeed the lifts
act by the full conjugation action on \(N\). Otherwise the lifts
act transitively on the simple factors, since \(N\) itself preserves
each. Adjoin two generators of one factor. Thus a drop of more
than one must be exactly two, with \(N\) perfect. Every proper
subgroup of a nontrivial perfect group has index at least five,
since the symmetric group on four letters is soluble.
For \(d\ge2\),
\[
               1+5^{d-1}\ \ge\
                 (1+2^{d-1})(1+2^{d-2}).
\]
Indeed equality holds at \(d=2\), and after subtracting one
the right side grows by a factor at most four at each step.
Apply \lem{cost} with \(m=5\). This proves the induction.

Finally take \(U=\F_2^{k+1}\) and \(w(H)=\mu(H,U)\).
No \(k\)-tuple generates \(U\). Equality in the mass bound
can be seen directly from \eqref{refine}. For any line \(N\)
the supplements \(H\) are \(U\) and the \(2^k\) hyperplanes
complementary to \(N\). These have M\"obius coefficients \(1\)
and \(-1\), respectively. For fixed \(D\ge N\), intersections
with the complements are all proper in \(D\) and their
contributions have the same sign. Thus
\(M(U)=(1+2^k)M(U/N)\), giving equality by induction.
\end{proof}

\paragraph{Equality for the finite group invariant.}
One can say exactly which finite groups have \(M(U)=P_{d(U)}\).
For \(d=0\) the group is trivial. For \(d=1\) it is cyclic, and
the divisor lattice gives \(M(C_n)=2^{\omega(n)}\), where
\(\omega(n)\) counts distinct prime divisors. Thus equality
means prime-power order. For \(d\ge2\) we claim that equality
holds precisely for groups of order a power of two.

First suppose \(U\) is a 2-group. Every proper subgroup is
strictly contained in its normalizer, by counting fixed points
of its action on its cosets modulo two. Hence every maximal
subgroup is normal of index two. Write \(\Phi\) for their
intersection. The quotient \(U/\Phi\) is elementary abelian
of rank \(d\), since generators modulo \(\Phi\) lift to generators.
If \(H\) does not contain \(\Phi\), then \(H\Phi<U\) by taking
a maximal overgroup. Downward induction in \eqref{mu} gives
\(\mu(H,U)=0\), since the only possibly nonzero terms strictly
above \(H\) lie above \(H\Phi\) and sum to zero. Thus \(M(U)\)
is the mass of the elementary abelian quotient.

Conversely, assume equality with \(d\ge2\) and use induction on
\(|U|\) with \(N,e\) as above. The quotient must attain equality.
If \(e=d\), all terms outside the interval above \(N\) vanish.
Every maximal subgroup has coefficient \(-1\), so \(N\le\Phi\).
A Sylow 2-subgroup maps onto the 2-group \(U/N\) and must then
generate \(U\) by itself.

If \(e=d-1\), equality in the part \(D=U\) of \lem{cost} requires
a supplement \(H\) with \([N:N\cap H]=2\), since \(d-1>0\).
Thus \(N\) is abelian, and \(N\cap H\) is normal in \(NH=U\),
hence trivial. This gives a central factor \(N\) of order two
and \(U=N\times H\). By induction \(H\) is a 2-group if \(e\ge2\).
If \(e=1\), it is cyclic of prime-power order. Odd order would
make \(U\) cyclic.

Finally, a drop of two is strict for \(d>2\). For \(d=2\) it
would give \(U=N\) nonabelian simple. Every maximal subgroup is
self-normalizing with at least five conjugates. A single class
of maximals cannot cover \(U\), since the conjugates of a maximal \(H\)
cover at most \(1+[U:H](|H|-1)<|U|\) elements. Yet each element
lies in some maximal subgroup. Hence the maximals alone contribute
more than \(P_2=6\). This completes the classification for \(M\).
Classifying arbitrary lists attaining equality would also
require equality in the restriction steps.

\section{Recognizing the surface from joint return densities}\label{average}

We now have to get a finite list of subgroups from the continuous
measure \(\nu_j\). Imagine drawing the five coordinates
\(F_\alpha(x)\) for a frame in the first group as \(x\) moves
over a small disk. The resulting patch in \(\R^5\) can carry
positive mass for the second surface only if the second group
contains an isometric copy of the frame, allowing inverses.
The measure will count these copies. A uniform bound on the count
is needed because the surface itself is unknown.

\subsection{Finding short coordinates even on a thin surface}\label{pack}

Let \(X=\Gamma\backslash\HH\) have genus at most \(G\).
Choose \(o\) over a point of \emph{maximum} injectivity radius
\(R\). The open disk about \(o\) of radius \(R\) projects
injectively. By Gauss--Bonnet,
\begin{equation}\label{radius}
                 2\pi(\cosh R-1)\le4\pi(G-1).
\end{equation}
Two noncommuting elements \(a,b\) realize the least nonidentity
displacement \(2R\) at \(o\). Indeed, only finitely many elements
can compete near \(o\). If all minimizers had the same axis,
moving a little farther from that axis would strictly increase
all their displacements by \eqref{axis}, leaving the others
above the old minimum. This contradicts the choice of \(o\).
Use \(a,b\) to choose a frame \(\alpha\) by \lem{five}.
Write \(L=2R\), so \(e^L\le (4G)^2\).

For another group \(\Pi\) giving a surface of genus at most \(G\),
consider the set
\begin{equation}\label{place}
          \PP_\Pi=\{h\Pi: h\in\Isom(\HH),\
                    \alpha_i\in h\Pi h^{-1}\ (1\le i\le5)\}.
\end{equation}
Call its members placements. A right multiplication by a member
of \(\Pi\) changes only the choice of lift. Different cosets giving
the same conjugated group are still counted separately.

\begin{lemma}\label{bound}
There is an absolute \(C\) with \(|\PP_\Pi|\le C G^{17}\).
\end{lemma}
\begin{proof}
We give the packing argument, related to
\cite[Lemmas~4 and 7 and \S6, pp.~11--12]{laws}.
At \(y=h^{-1}o\) the conjugates of \(a,b\) move \(y\) by \(L\).
We first show that no nonidentity element of \(\Pi\) moves \(y\)
by less than \(u=c e^{-L}\), for a small absolute \(0<c<1\).
This avoids any dependence on the shortest closed geodesic
elsewhere on the surface.

If such an element \(w\) existed, choose one of the two conjugates,
say \(v\), not commuting with \(w\). By \eqref{axis},
\[
       \sinh \frac{d(z,wz)}2=\sinh\frac{\ell_w}2\,\cosh d(z,l_w).
\]
Changing \(z\) from \(y\) to \(v^{-1}y\) increases the right
side by at most a factor \(e^L\), since distance to the axis is
1-Lipschitz. Take \(c\) with \(c<\eta\) and
\(e^L\sinh(c e^{-L}/2)<\sinh(\eta/2)\) for all \(L\ge0\),
for example by convexity of \(\sinh\) on the positive half-line.
Then \(w,vwv^{-1}\) both move \(y\) by less than \(\eta\).
By \lem{margulis} they commute. Their common axis would be
preserved by \(v\), a contradiction.

On the part of \(\Pi\backslash\HH\) with minimum displacement
at least \(u\), take a maximal \(u/4\)-separated set. The
disjoint embedded disks of radius \(u/8\) give \(O(Gu^{-2})\)
centers. Fix one lift of each center. For each placement we can
choose its representative so that \(h^{-1}o\) lies within \(u/4\)
of one of these lifts. Each of \(h^{-1}ah,h^{-1}bh\) then
moves that lift by at most \(L+1\). Its orbit is \(u\)-separated,
so disk packing gives \(O(e^L u^{-2})\) choices per element.

The ordered pair determines \(h\) if it exists. An isometry
centralizing both \(a,b\) fixes their attracting and repelling
endpoints, hence at least three points at infinity. Such an
isometry is the identity, even allowing orientation reversal.
The number of placements is therefore
\[
          O\bigl(Gu^{-2}(e^L u^{-2})^2\bigr)
             =O(G e^{8L})=O(G^{17})
\]
by \eqref{radius}.
\end{proof}

\subsection{Counting on a patch of the observation space}\label{patch}

Fix a bounded open disk \(U\) in the plane. For a list
\(\beta=(\beta_1,\ldots,\beta_j)\) of arbitrary hyperbolic translations
of the plane define
\[
 \mathcal B_\beta=\{(F_\alpha(x),F_\beta(x)): x\in U\}
                           \subset\R^{5+j}.
\]
Allow \(j=0\). This is a Borel set, for instance by exhausting
\(U\) by compact disks. It is legitimate to test the measured
law on a set defined using a proposed surface. We are proving
uniqueness, so we may compare two complete candidates using the
same test set. An individual tuple might account for only a sliver
of the patch. Summing all lifts of one placement gives its full area.

\begin{lemma}\label{identity}
For \(Z=\Pi\backslash\HH\),
\begin{equation}\label{read}
 \nu_{5+j}^{Z}(\mathcal B_\beta)=
 \frac{2^{5+j}\area(U)}{A_Z}
 \#\{h\Pi\in\PP_\Pi:\ \beta_i\in h\Pi h^{-1}\ (1\le i\le j)\}.
\end{equation}
\end{lemma}
\begin{proof}
Expand \eqref{measure} over ordered tuples \((\delta,\epsilon)\)
in \(\Pi^{5+j}\) on a fundamental polygon \(D_\Pi\). For each
tuple we count the area of the set of \(y\in D_\Pi\) such that
\begin{equation}\label{meet}
      F_\delta(y)=F_\alpha(x),\qquad
      F_\epsilon(y)=F_\beta(x)\qquad\text{for some }x\in U.
\end{equation}
There are only countably many tuples. We can discard all those
for which this area is zero.

As in \prop{match}, let \(T=C_\alpha^{-1} C_\delta\), now over
\(\R\). On the set in \eqref{meet} we have \(TQ(y)=Q(x)\).
Positive area makes the minor identities hold everywhere.
The constant case of \lem{linear} is impossible. All five
\(f_{\delta_i}\) would be constant, forcing each \(\delta_i\)
to be the identity, while all five target values exceed 1.
Thus \(x=hy\) for a unique plane isometry \(h\).
In particular \(F_\delta=F_\alpha\circ h\) identically.
The second equality in \eqref{meet} holds on the same positive-area
set and so also extends identically. By the axis description,
\[
       \delta_i=h^{-1}\alpha_i^{\pm1}h,\qquad
       \epsilon_i=h^{-1}\beta_i^{\pm1}h .
\]

Conversely every such tuple in \(\Pi\) contributes exactly
\(\area(U\cap hD_\Pi)\) before normalization, by injectivity
of \(F_\alpha\). For a given \(h\) the signs give \(2^{5+j}\)
ordered tuples, even when there are repetitions, since none
of the target transformations has order one or two. No tuple
is counted for two isometries, again by injectivity.
Finally, within one coset \(h\Pi\) the polygons \(h\pi D_\Pi\)
tile the plane up to null boundaries. Their intersections
with \(U\) have total area \(\area(U)\). This proves
\eqref{read} and explains why no injectivity assumption on the
projection of \(U\) was needed.
\end{proof}

\subsection{From a list of returns to two lists of subgroups}\label{condition}

Let \(Y=\Lambda\backslash\HH\) also have genus at most \(G\).
Take an ordered list \(B\) of \(q\) hyperbolic translations
beginning with \(\alpha\). To make shifts of placements easy to
describe, write \(u=h^{-1}\). The placements satisfying these \(q\)
requirements form the disjoint union
\[
 S(B)=\bigsqcup_{\Pi=\Gamma,\Lambda}
     \{\Pi u:\ u\in\Isom(\HH),\ uBu^{-1}\subset\Pi\}.
\]
Here inclusion is entry by entry. Each coset keeps its surface
label. Its associated group \(u^{-1}\Pi u\) is independent of
the representative. For \(B=\alpha\) the union contains the
identity placement on \(X\) and has at most \(C G^{17}\)
members by \lem{bound}.

Suppose the surfaces are nonisometric but the data agree through
\(m\ge q\) particles. The areas agree by \(R_1\), and
\lem{undo} gives equality of the measures. By \lem{identity}
the two parts of \(S(B)\) then have the same size.
Assume from now on that the union is nonempty. Choose one placement on
\(X\) and call its group \(\Gamma_*\). Replace every placement
on either surface by the subgroup
\[
                         \Gamma_*\cap u^{-1}\Pi u.
\]
Count the first list positively and the second negatively,
combining equal subgroups. The weight at \(\Gamma_*\) is
positive. No conjugate of \(\Lambda\) can contain \(\Gamma_*\),
since the resulting covering would have degree one by equal area.
Appending any tuple from \(\Gamma_*\) to \(B\), omitting
identities, tests whether all its elements belong to the
intersection. Thus by \lem{identity} all the tests of
\thm{mass} through length \(m-q\) vanish. Consequently
\begin{equation}\label{testcost}
        2^{(m-q)(m-q+1)/2}\le P_{m-q+1}\le |S(B)|.
\end{equation}

Already \(B=\alpha\) gives \(b(G)\le\sqrt{34\log_2 G}+O(1)\).
This proves the upper order of growth without any concentration
estimate. To get the sharp constant we will spend
\(o(\sqrt{\log G})\) particles choosing \(B\) so there are only
\(G^{1+o(1)}\) placements left. The freedom to choose
\(\Gamma_*\) \emph{afterwards} matters. The identity placement
need not survive.

\subsection{How to reduce the number of placements}\label{thin}

We adapt the concentration argument of requirebuzz
\cite[\S3, pp.~4--7]{laws}. There, a path of distance observations
compares the frames at its endpoints. Here a translated copy of
a list does the job exactly. In a thin region many lifts of one placement can
have centers in a single small disk. We will count all of them
in that disk and recover the count on the surface by integrating
over a fundamental domain.

\begin{lemma}\label{reduce}
For every pair of candidate surfaces there is a list \(B\) as
above with \(q=O((\log G)^{1/4})\) for which
\[
         1\le |S(B)|\le
         G\exp\left(O\left(\frac{\log G}{\sqrt{\log\log G}}\right)\right)
\]
as \(G\to\infty\), with absolute constants.
\end{lemma}
\begin{proof}
We need a way to narrow the list without specifying which
placement is to survive. For instance, two placements on the
same surface can be related by a shift \(u\mapsto ug\).
We can insist that this relation occur without naming either
endpoint.

For a placement \(\Pi u\), membership of \(\Pi u g\)
in \(S(B)\) is equivalent to \(u(gBg^{-1})u^{-1}\subset\Pi\).
Thus to require one or two specified right translates of a
placement to survive we need only append one or two conjugated
copies of \(B\). These extra transformations may be outside
\(\Gamma\), which is why \lem{identity} allows arbitrary
hyperbolic translations. We use orientation-preserving shifts
\(g\), allowing either orientation for \(u\).

Start with \(B=\alpha\) and fix a parameter \(K\ge4\).
Whenever such an extension leaves a positive number of placements
strictly smaller than the current count divided by \(K\), make
that extension. At each step the list length at most triples.
At termination put \(S=S(B),\ n=|S|\). Then
\begin{equation}\label{listlength}
                q\le5\cdot3^{1+\log(CG^{17})/\log K}.
\end{equation}
The stopping rule is our source of uniformity. For any fixed
one or two shifts, if \emph{one} member of \(S\) stays in \(S\)
under all of them, at least \(n/K\) do. The shifts can be
arbitrarily large. We choose the whole list by comparing the
candidates before assuming that any of their observations agree.

\paragraph{Crowding in one disk.}
Put the origin \(o\) at \(i\), write \(|g|=d(o,go)\) and fix
\(r_0=1/10\). A lift of \(\Pi u\) means any representative \(u\),
with center \(uo\). Let \(M\) be the largest number of lifts of
members of \(S\) with centers in one closed disk of radius \(r_0\),
on one surface and of one orientation. Include different lifts
of a single placement. Compactness modulo the group and local
finiteness give a finite maximum. A disk of any fixed radius
contains \(O(M)\) such lifts, by a bounded covering.

For each \(\Pi u\in S\) there are \(O(M)\) shifts \(g\) of
bounded displacement with \(\Pi ug\in S\). Indeed, fixing one
lift \(u\) gives distinct lifts \(ug\), even when their projected
placements coincide. By the stopping rule, only \(O(KM)\)
different shifts of bounded displacement occur anywhere. Take
the \(M\) lifts in a maximizing disk and multiply on the left by
the inverse of one of them. The resulting \(M\)-element set
\(P\subset\mathrm{PSL}_2(\R)\) satisfies
\[
                  |P^{-1}P|\ll KM ,
\]
since each difference is a shift of displacement at most \(2r_0\).

\paragraph{Concentration along one motion.}
Some left coset of a one-parameter subgroup \(T\) contains
at least \(MK^{-c}\) members of \(P\), with \(c\) an absolute
positive integer. We include the quantitative argument of
\cite[Lemma~5]{laws}, since the polynomial dependence on \(K\)
is important. For the projective composition problem compare
Elekes and Kir\'aly \cite[Theorem~2 and Lemma~3]{EK}.

Lift \(P\) once per element to \(A\subset\mathrm{SL}_2(\R)\).
The double cover gives \(|A^{-1}A|\le H M\) for \(H=O(K)\),
\(H\ge2\). Let \(r(g)\) count pairs \(x,y\in A\) with
\(xy^{-1}=g\). Rewriting \(xy^{-1}=zw^{-1}\) as
\(z^{-1}x=w^{-1}y\) and using Cauchy--Schwarz gives
\(\sum_g r(g)^2\ge M^3/H\). The symmetric set
\(V=\{g:r(g)\ge M/(2H)\}\) contains the identity and accounts
for at least half this sum, since \(\sum_g r(g)=M^2\).
Thus \(\sum_{g\in V}r(g)\ge M^2/(2H)\) and \(|V|\ge M/(2H)\).

For each element of \(V^j\) fix a factorization into \(j\)
members of \(V\). Write each factor as \(x_i y_i^{-1}\) in
all possible ways. For fixed \(a_0\in A\) record
\[
         (a_0^{-1}x_1,\ y_1^{-1}x_2,\ldots,
                           y_{j-1}^{-1}x_j,\ y_j^{-1}a_0).
\]
Multiplication gives the product up to conjugacy by \(a_0\),
hence the chosen factorization. Knowing \(x_1\) and the first
factor gives \(y_1\), and so on. Therefore
\[
            |V^j|(M/(2H))^j\le (HM)^{j+1}.
\]
A maximal disjoint family of \(vV\) with \(v\in V^4\) has
size at most \(|V^5|/|V|=H^{O(1)}\), and the corresponding
\(vV^2\) cover \(V^4\). Adding inverses of the translating
elements if needed, \(V^2\) is an \(H^{O(1)}\)-approximate group.

By Breuillard, Green and Tao
\cite[preprint, Definitions~1.1--1.2 and Theorem~2.5]{BGT}, \(V^2\)
lies in \(H^{O(1)}\) left cosets of an abelian subgroup. We are
in dimension two and characteristic zero, so the nilpotency
class in their theorem is at most one. Some \(y\in A\) has
\(|Vy\cap A|\ge M/(2H)\) by the pair count above. Right
translation by \(y\) conjugates the covering subgroup. Take
a largest intersection with one resulting coset and divide by
one of its members on the left. The differences are commuting
determinant-one matrices. After projection they lie in the
centralizer of any nonidentity one of them, a one-parameter
subgroup of \(\mathrm{PSL}_2(\R)\). For a singleton use any
such subgroup. This gives the claimed coset, increasing \(c\)
to absorb constants.

\paragraph{From one disk to many placements.}
For \(\Pi u\in S\) put
\[
 E_u=\{t\in T: |t|\le2r_0,\ \Pi ut\in S\},\qquad
 S_j=\{\Pi u\in S: |E_u|\ge MK^{-j}\}.
\]
This definition is independent of the representative. Undo the
common left translation used to form \(P\). Choose one lift \(u\)
in the resulting large coset of \(T\). For every lift \(v\) in
that coset from the same disk, \(u^{-1}v\in T\) and
\(d(uo,vo)\le 2r_0\). This gives at least \(MK^{-c}\) distinct shifts in
\(E_u\). Each occurs at least \(n/K\) times, so
\(\sum_{\Pi u\in S}|E_u|\ge nMK^{-c-1}\). Since \(|E_u|\ll M\),
\begin{equation}\label{many}
                  |S_j|\gg nK^{-c-1}\qquad(j\ge c+2).
\end{equation}

\paragraph{How far to the next coset?}
Large \(M\) need not violate the area bound by itself. The
placements in one disk could all be related by rotations about
the same point, for example. We shall show that high concentration
along \(T\) forces separation in other directions. The extra
area will compensate for the large local count.

Write \(N\) for the normalizer of \(T\) in
\(\mathrm{PSL}_2(\R)\). In the elliptic, hyperbolic and parabolic
cases respectively it preserves the center, the unordered pair
of endpoints, or the single fixed point at infinity of \(T\).
These stabilizers are exactly the normalizers, as is seen by
moving the fixed data to \(i\), \(\{0,\infty\}\) or \(\infty\).
In particular
\begin{equation}\label{transverse}
             T\cap hNh^{-1}=\{1\}\qquad(h\in\mathrm{PSL}_2(\R)\setminus N).
\end{equation}
A nonidentity rotation fixes only its own center, a translation
cannot preserve a different pair of endpoints, and a parabolic
has no second fixed point at infinity.

For \(j\ge c+2\) let \(\rho_j\) be the minimum of \(|u^{-1}v|\)
over lifts of \(S_j\) on the same surface and of the same
orientation with \(u^{-1}v\notin N\). The lifts may represent
one placement. In fact for any \(u\) in question, \(ua,ub\)
are lifts of the same placement since \(a,b\) belong to its
group. They cannot both be in \(uN\). A surface group intersects
\(N\) in commuting elements, by the fixed-point description
and the axis facts in \sect{coordinates}. For each first
placement we may fix one lift, leaving finitely many second
lifts within distance \(L\). This gives attainment and, since
\(S_j\subseteq S_{j+1}\),
\[
                0\le\rho_{j+1}\le\rho_j\le L .
\]
We use two nearby levels to allow some loss when counting
incidences. Put \(k=j+2,\ R=\rho_j,\ r=\rho_k\). We will prove
\begin{align}
 M&\ll K^{2j+1}e^{R-r/2}\quad (r\ge1),&
 M&\ll K^{2j+5}\quad (r<1),\label{localmass}\\
 |S_k| e^{r/2}&\ll GM .\label{areamass}
\end{align}
The first line bounds the number of lifts in one disk. The
second bounds the number of placements by integrating overlap.
Their exponential factors will cancel up to \(e^{R-r}\).

\paragraph{The local estimates.}
Take lifts \(u,v\) realizing \(R\) and write \(h=u^{-1}v\).
For every \(t\in E_u,\ z\in E_v\), the two shifts
\(t^{-1}h,t^{-1}hz\) take \(ut\) to \(v,vz\), respectively.
Thus at least \(n/K\) placements admit both shifts.
For fixed \(t\), summing over \(z\) gives at least \(nMK^{-j-1}\)
incidences. Write \(s\) for a lift of a starting placement.
If the first endpoint \(st^{-1}h\) represents a placement
outside \(S_k\), it admits fewer than \(MK^{-k}\) possible
shifts \(z\) to the second endpoint. Together such starting
placements cost at most \(nMK^{-k}\) incidences. All others
give \(O(M)\) each. Since \(k=j+2\), the number of starting
placements giving a first endpoint in \(S_k\) is
\(\gg nK^{-j-1}\).

Sum over \(t\) and choose a single starting lift \(s\) for
which \(\gg MK^{-2j-1}\) choices of \(t\) work. The resulting
\(st^{-1}h\) belong to distinct left cosets of \(N\) by
\eqref{transverse}. Their centers are therefore \(r\)-separated
and within \(R+2r_0\) of \(so\). For \(r\ge1\) there are
\(O(e^{R-r/2})\) such points. Indeed the open disk of radius
\(r/2\) holds at most one. In each remaining radial band of
width \(1/2\) and outer radius \(\rho\), two points have
angular separation \(\theta\gg e^{r/2-\rho}\), since
\[
        \cosh r\le\cosh(1/2)+2\sinh^2\rho\,\sin^2(\theta/2).
\]
Sum the geometric bounds over the bands. This proves the
first estimate in \eqref{localmass}.

If \(r<1\), start instead with lifts realizing \(r\) at level
\(k\), again writing \(h=u^{-1}v\). The \(t^{-1}hz\) for
\(t\in E_u,\ z\in E_v\) are all distinct by \eqref{transverse}.
They have bounded displacement and each occurs at least once.
The earlier shift count gives \(M^2K^{-2k}\ll KM\), proving
the second estimate.

\paragraph{The area estimate.}
Work on one surface and in one orientation at a time.
For \(r<4\) put a disk of radius \(r_0\) at every lift of
\(S_k\). The overlap is at most \(M\). For \(r\ge4\) we give
each lift \(u\) the image under \(u\) of one region of area
\(\gg e^{r/2}\) strictly inside the disk of radius \(r/2\)
about \(o\). Lifts whose regions cover a given point lie in
one left coset of \(N\) by the definition of \(r\). We choose
the region so that even within this coset only \(O(M)\) lifts
can cover the point.

If \(T\) has a fixed point at infinity, take a rotation \(a_0\)
about \(i\) sending \(\infty\) to such a point. Use the
\(a_0\)-image of
\[
             |x|<1/10,\qquad 4e^{-r/2}<y<5e^{-r/2}.
\]
The formula \(\cosh d(i,x+iy)=(1+x^2+y^2)/(2y)\) gives
containment, and integration of \(dx\,dy/y^2\) gives the area.
There are at most two possible images \(u a_0\infty\) within
the coset. For each choice send that image to infinity in a
common chart. There the maps \(u a_0\) have the form
\((x,y)\mapsto(\alpha\pm\lambda x,\lambda y)\), \(\lambda>0\).
For a fixed covered point \((X,Y)\),
\[
       Y e^{r/2}/5<\lambda<Y e^{r/2}/4,\qquad
                       |\alpha-X|<\lambda/10 .
\]
All the centers \((\alpha,\lambda)\) thus lie in a disk of
bounded radius, so there are \(O(M)\) lifts for each choice.

In the elliptic case the center of rotation has a common image
under the coset. Write \(\rho\) for its original distance to
\(o\). If \(\rho<1\), use a disk about \(o\) of radius \(r/2-1\).
All contributing centers are already within distance one of the common
image. Otherwise take an arc of length \(1/5\) centered at \(o\)
on the circle of radius \(\rho\) about the rotation center.
Extend it radially outward through \(r/2-1\). The triangle
inequality gives containment and the radial area factor is
\(\sinh(\rho+t)/\sinh\rho\ge e^t\). A covered point determines
a direction from the common image. The contributing centers
are all within arc length \(1/10\) of that direction on the
initial circle.

In all cases the overlap is \(O(M)\). Integrate over a fundamental
domain. Each placement contributes one whole region's area after
summing over all its lifts, even if the projection of the region
overlaps itself. The two surfaces have area \(O(G)\), proving
\eqref{areamass}.

\paragraph{Choosing the level.}
Combining \eqref{many}, \eqref{localmass} and \eqref{areamass}
gives
\[
           n\ll G K^{2j+c+6}\exp(\rho_j-\rho_{j+2}).
\]
For \(a=\lceil\sqrt{\log\log G}\rceil\), one of
\(j=c+2,c+4,\ldots,c+2a\) has
\(\rho_j-\rho_{j+2}\le L/a\) by telescoping.
Choose \(\log K=100\log G/\log\log G\), with natural logarithms.
Since \(L=O(\log G)\), this gives the stated bound on \(n\).
In \eqref{listlength} the exponent of \(\log G\) is at most
\(17\log(3)/100+o(1)<1/4\), as required.
\end{proof}

\begin{proof}[Conclusion of the upper bound in \thm{particles}]
For two nonisometric surfaces agreeing through order \(m\),
choose \(B\) by \lem{reduce}. If \(m<q\) we are done. Otherwise
\eqref{testcost} gives
\[
       m\le q+\sqrt{2\log_2 |S(B)|}
         \le \sqrt{2\log_2 G}\left(1+
                           O\left(\frac1{\sqrt{\log\log G}}\right)\right).
\]
One more particle than the largest possible order of agreement
suffices. This proves the desired upper bound.
\end{proof}

\section{The first difference can require many particles}\label{lower}

We construct two covers of the same base. For a loop based at a
point of the base, lifting the loop gives a permutation of the
sheets. A particle following that loop can return to its starting
sheet precisely when the permutation fixes it. Several loops
must fix the \emph{same} sheet. We first arrange that fewer than
\(r\) loops always give equal counts. Then we must make sure that
the differences at order \(r\) do not cancel when we average over
all the starting points and all the loops.

\subsection{Changing the trace without changing the answers}

The aim is to hide one bit, the trace of a binary matrix, from
anyone who knows its values on fewer than \(r\) vectors.
Allowing all \(r^2\) entries to vary would use too many
sheets for the sharp constant. Upper triangular matrices suffice, bringing the cost
down to \(h=r(r+1)/2\) bits before imposing the trace.

Let \(E=\F_2^r\), \(r\ge2\), with an ordered basis. Write
\(\mathcal T\) for the space of upper triangular matrices and
\(W\) for its additive subgroup of trace zero. Each \(C\in W\)
acts on \(E\oplus E\) by the shear \((x,y)\mapsto(x,y+Cx)\).
Form the semidirect product \(P=(E\oplus E)\rtimes W\) and
use the two sets of sheets
\[
        Y_i=\{(A,u): A\in\mathcal T,\
                       \tr A=i,\ u\in E\},\qquad i=0,1 .
\]
Their common size is \(D=2^{h+r-1}\). The action is
\begin{equation}\label{action}
       (x,y,C)(A,u)=(A+C,\ u+y+(A+C)x).
\end{equation}
Indeed the product of \((x,y,C)\) with \((z,w,B)\) is
\((x+z,y+w+Cz,C+B)\), which gives the same formula by
substitution. We can change \(A\) arbitrarily within its trace
class by \(C\), and then \(u\) arbitrarily by \(y\). Both actions
are transitive.

Write \(m_i(g_1,\ldots,g_j)\) for the number of common fixed
sheets in \(Y_i\). An element with nonzero shear part fixes no
sheet. For a list \((x_k,y_k,0)\), fixing a sheet amounts to
\begin{equation}\label{constraint}
                             A x_k=y_k\quad(1\le k\le j).
\end{equation}
The coordinate \(u\) is free. If the \(x_k\) span a proper
subspace, take a nonzero linear functional \(\lambda\)
vanishing on it. Let \(a\) be the index of its first nonzero coordinate.
Then \(e_a\lambda\) has just one nonzero row and that row
starts with zeros up to the diagonal entry \(1\). Adding this upper triangular matrix
changes the trace by one and leaves all constraints unchanged. Thus \(m_0=m_1\) for
every \(j<r\).

For \(r=2\), prescribing \(Ae_1=0\) still leaves the
bottom right entry free. Adding \(Ae_2=0\) forces the
zero matrix, giving four sheets against none. But adding
\(Ae_2=e_2\) instead gives none against four.
We therefore separate two kinds of loops geometrically.
Put
\[
      H=\{(x,0,0):x\in E\},\qquad
      W_0=\{(0,0,C):C\in W\}.
\]
On tuples in \(H\), \(m_0-m_1\) is nonnegative, and equals
\(2^r\) when the \(x_k\) span. On tuples in \(W_0\) it
vanishes. The same conclusions hold after conjugating the
entire tuple by one group element.

\subsection{Separating the two kinds of loops}\label{ends}

Use a genus-\(r\) left end and a genus-\((h-1)\) right
end, each with one boundary. Join them by a chain of copies
of a fixed genus-one piece with two boundaries. As in
\sect{horizon}, use cuffs of length one. This gives a closed
base \(B_0\). Map the first generators of the handle pairs on
the left to a basis of \(H\), those on the right to a basis
of \(W_0\), and all partners and connecting handles to the
identity. The boundary words map to the identity. By the surface
presentation these assignments give a homomorphism
\(\rho:\pi_1(B_0)\to P\). It is onto because commutators
of shears with elements of \(H\) supply the second copy of \(E\).
For each \(i\), the diagonal matrix with ones at \(i\) and
one other position has trace zero and sends \(e_i\) to \(e_i\). The transitive actions \eqref{action}
give connected \(D\)-sheeted covers \(X_0,X_1\).

\begin{center}
\includegraphics[page=2,width=.99\linewidth]{diagram.pdf}
\end{center}
\noindent
The diagram shows the case \(r=2\), with the middle chain
shortened. The right end is needed for connectedness. Its distance
from the left end controls cancellation.

On a small open disk \(U\) in the left end we can represent the
\(r\) chosen generators by loops of length at most \(L=O(r)\),
using a common change of base point. Indeed build this end out of
\(r\) one-holed tori attached to a sphere with \(r+1\) holes,
made from \(r-1\) pairs of pants. Paths to the tori traverse only
\(O(r)\) pieces of bounded diameter. Take \(R=2\sqrt r\,L\).
Make the distance between the ends greater than \(4R\).
This takes \(O(r^2)\) joining pieces, since each contributes a
fixed positive distance between its boundaries. The genus of
each cover is
\begin{equation}\label{genus}
              1+D\bigl(g(B_0)-1\bigr)=2^{r^2/2+3r/2+O(\log r)} .
\end{equation}

\subsection{Why separation survives averaging}

For \(p\in B_0\), let \(s_\gamma(p)=d(x,\gamma x)\) using a
lift \(x\) and the deck group of the base. Identify that group
with \(\pi_1(B_0)\). Changing the paths that identify the
sheets conjugates all labels simultaneously. By
\eqref{periodize}, expanding the product of the \(j\) kernels
and summing over sheets gives
\begin{equation}\label{expansion}
 R_j^{X_i}(\mathbf t)=\frac1{D A_{B_0}}\int_{B_0}
     \sum_{\gamma_1,\ldots,\gamma_j}
            m_i(\rho\gamma_1,\ldots,\rho\gamma_j)
            \prod_{a=1}^j p_{t_a}(s_{\gamma_a}(p))\,dp .
\end{equation}
The summands are nonnegative and the heat kernels finite.
This is the joint version of the covering calculation in
\cite[\S2]{loops}. It proves equality for \(j<r\).

At \(j=r\), set all times equal to \(t\). First keep the tuples
whose lengths are all at most \(R\). The union of the loops
cannot visit both ends, since they all pass through the same
point and the ends are more than \(4R\) apart. The subgroup
from the complement of the open right end has image \(H\)
up to conjugacy, and the other complement gives \(W_0\).
Thus all these terms contribute nonnegatively to the difference
in the order \(X_0,X_1\). For \(p\in U\) the chosen generators
have based geodesic representatives no longer than \(L\), and
their fixed-count difference is \(2^r\). By \eqref{gauss}
their contribution after integration is at least
\[
                  c_{B_0,r}\,t^{-r} \exp(-rL^2/(4t)).
\]

The remaining tuples have some length greater than \(R\).
Keep half of the corresponding Gaussian exponent for summation
and bound the other half by \(-R^2/(8t)\).
The disk count used in \sect{inversion} gives
\(\sup_p\sum_\gamma\exp(-s_\gamma(p)^2/8)<\infty\)
on this fixed base. Thus the remaining terms have total absolute
contribution at most
\[
                  C_{B_0,r}\,t^{-r} \exp(-R^2/(8t))
                         \qquad(0<t\le1).
\]
Since \(R^2>2rL^2\), these cannot cancel the positive
contribution for small \(t\).

This proves the examples in \thm{particles}. Given large \(G\),
take \(r=\lfloor\sqrt{2\log_2 G}\rfloor-C_0\) for a sufficiently
large absolute integer \(C_0\). By \eqref{genus} the examples
have genus at most \(G\), so \(b(G)\ge r\). This finishes the proof.

Already \(r=2\) gives isospectral surfaces on which the return
density \(K_X(t,p,p)\) at a uniform random point has different
distributions for every sufficiently small \(t\). Its mean
is the same, but its second moment differs.

\section{Counting cycles in heat networks}\label{graphs}

On a finite connected graph \(F\), assign a positive time \(t_e\)
to each edge. Integrate a product of kernels, with one variable
on \(X\) per vertex. Using area measure, put
\[
 I_F^X(\mathbf t)=\int_{X^{V(F)}}\prod_{e=vw}
                   K_X(t_e,x_v,x_w)\prod_v dx_v .
\]
A single vertex has value \(A_X\). A bouquet of \(j\) loops on
one vertex has value \(A_XR_j^X(\mathbf t)\).
The number of independent cycles is
\(c(F)=|E(F)|-|V(F)|+1\), the number of edges outside a
spanning tree.

\begin{corollary}\label{network}
Among surfaces of genus at most \(G\), the least cycle budget
sufficient to determine the surface from all heat networks up to
that budget is asymptotic to \(\sqrt{2\log_2 G}\). This holds even when
the graphs must be simple and planar with maximum degree three,
and all edges of all graphs use one common unknown time.
The number of vertices is unrestricted.
\end{corollary}
\begin{proof}
For the lower bound use the covers of \sect{lower}. Expand each
edge kernel over lifts of its two endpoints on the base as in
\eqref{expansion}. Fix the base points at the vertices and one
path class for every edge. A sheet at the root propagates uniquely
over a spanning tree. The edge conditions outside that tree now
require the root sheet to be fixed by \(c(F)\) permutations, one
for each resulting based loop. The remaining kernel factors are
the same on both covers. Thus the numbers of compatible choices
agree whenever \(c(F)<r\). Integration and nonnegative summation
give equality, including at arbitrary edge times.

For the upper bound we spell out the time and graph reductions
of Gladden \cite[\S\S3--4]{planar}, since the cycle budget must
remain unchanged. First recover the common time \(\tau\).
A cycle of length \(n\ge3\) gives
\(\sum_\lambda e^{-n\tau\lambda}\), with eigenvalues repeated.
These are all moments starting at degree zero of the finite
measure putting mass \(e^{-3\tau\lambda}\) at \(e^{-\tau\lambda}\)
on \([0,1]\). Thus the scaled spectrum is known. Since we also
know area, the leading heat trace
\[
            \sum_\lambda e^{-s\tau\lambda}
                          \sim A_X/(4\pi s\tau)\qquad(s\downarrow0)
\]
determines \(\tau\). Here the leading term also follows from
\eqref{plane} at zero by scaling \(u\) by \(\sqrt{s\tau}\),
with all other terms of \eqref{periodize} exponentially small
by compactness and \eqref{gauss}.

Subdivide each edge independently into a path of positive
integer length. This preserves \(c(F)\) and the graph restrictions.
The semigroup property therefore gives the data at arbitrary
positive integer multiples of \(\tau\) on each edge. Expand each
kernel in spectral projectors. The result has the form
\[
                I_F^X(\mathbf t)=
                 \sum_{\boldsymbol\lambda} a_{\boldsymbol\lambda}
                           e^{-\sum_e t_e\lambda_e}.
\]
The expansion is absolutely integrable at every positive time
vector. Indeed by Cauchy--Schwarz the sum of absolute kernel terms
on one edge is bounded by
\((K_X(t,x,x)K_X(t,y,y))^{1/2}\).
Hence placing mass \(a_{\boldsymbol\lambda} e^{-\tau\sum_e\lambda_e}\)
at the vector \((e^{-\tau\lambda_e})_e\) gives a finite signed
measure on a cube. The subdivision data determine all its moments,
so determine the measure and therefore the value at all positive
times.

Finally use \(j\) disjoint triangles with a tree joining them.
For \(j\ge2\) take a tree of maximum degree three with \(j\)
leaves and identify each leaf with one vertex of its own triangle.
For \(j=1\) take just a triangle. This simple planar graph has
maximum degree at most three and cycle count \(j\).
Integrate the two free vertices on each triangle to get a diagonal
kernel at the sum of its three edge times. Let the tree times
decrease to zero. Conditional on a uniform root, the tree kernels
give transition probabilities along the edges. All leaves
converge in probability to the root, so the bounded continuous
product gives \(A_XR_j^X\) in the limit. Now apply \thm{particles}.
\end{proof}

\section{Questions}\label{questions}

Can we recover the surface if all particles in one trial must
use the same time? Even knowing every \(R_j^X(t,\ldots,t)\)
for every \(t>0\) gives only the distribution of \(K_X(t,p,p)\)
separately at each time. It does not directly pair the value
at time one with the value at time three for the same \(p\).
In the spectral expansion, different tuples of eigenvalues with
the same sum are combined. Our examples separate at equal times,
but the inversion in \lem{undo} uses independent variables.

For a stationary observer, what is the best universal multiple
of the diameter in \thm{point}? Does equality of all local heat
returns at even one pair of points on two surfaces force them
to have a common finite Riemannian cover? The genus-four example
has such a cover. Finally, the observations in this paper are
exact. A quantitative theory for finite timing precision would
have to distinguish the very small differences visible in
\sect{ends} from errors of observation.

\section*{Verification}\label{verification}
Extract \texttt{hyperbolic-returns-checks.zip} and run
\texttt{python3 -IB checks/verify.py} from its root. The program checks the displacement and Gram identities on
rational examples, the five coordinates, the two actions of
the group of order \(168\) in \prop{bad}, the subgroup identities
on eleven small groups and the triangular construction in dimensions
two and three. The proofs do not depend on
these calculations.

A separate AI reviewer audited the mathematics and exposition of
the 20-page draft of 2 January 2027 and proposed the stronger
bounds and genus-four example. The same reviewer then checked
the revised proofs in the 27-page draft. No formal verification
was performed.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\setlength{\parskip}{0pt}

\bibitem{Assaad} O.~J.~Assaad,
\href{https://arxiv.org/abs/2609.27967v2}{Reconstruction of heat geometry from a scalar process},
arXiv:2609.27967v2 (2026).

\bibitem{BGT} E.~Breuillard, B.~Green and T.~Tao,
\href{https://doi.org/10.1007/s00039-011-0122-y}{Approximate subgroups of linear groups},
\emph{Geom. Funct. Anal.} \textbf{21} (2011), 774--819.
\href{https://arxiv.org/abs/1005.1881v1}{Preprint}.

\bibitem{BT} R.~Brooks and R.~Tse,
\href{https://doi.org/10.1017/S0027763000002518}{Isospectral surfaces of small genus},
\emph{Nagoya Math. J.} \textbf{107} (1987), 13--24.

\bibitem{BTfix} R.~Brooks and R.~Tse,
\href{https://doi.org/10.1017/S0027763000001860}{Correction to \emph{Isospectral surfaces of small genus}},
\emph{Nagoya Math. J.} \textbf{117} (1990), 227.

\bibitem{Brown} K.~S.~Brown,
\href{https://doi.org/10.1006/jabr.1999.8221}{The coset poset and probabilistic zeta function of a finite group},
\emph{J. Algebra} \textbf{225} (2000), 989--1012.

\bibitem{Burness} T.~C.~Burness,
\href{https://doi.org/10.1017/9781108692397.009}{Simple groups, generation and probabilistic methods},
in \emph{Groups St Andrews 2017 in Birmingham}, Cambridge University Press,
2019, 200--229. \href{https://seis.bristol.ac.uk/~tb13602/docs/burness_article.pdf}{Author version}.

\bibitem{BCDS} P.~Buser, J.~Conway, P.~Doyle and K.-D.~Semmler,
\href{https://arxiv.org/abs/1005.1839v1}{Some planar isospectral domains},
\emph{Int. Math. Res. Not.} (1994), 391--400.

\bibitem{cover} B.~de Smit, R.~Gornet and C.~J.~Sutton,
\href{https://arxiv.org/abs/0905.0380v2}{Sunada's method and the covering spectrum},
arXiv:0905.0380v2 (2010).

\bibitem{Detomi} E.~Detomi and A.~Lucchini,
\href{https://doi.org/10.1112/S0024609303002297}{Recognizing soluble groups from their probabilistic zeta functions},
\emph{Bull. London Math. Soc.} \textbf{35} (2003), 659--664.

\bibitem{EK} G.~Elekes and Z.~Kir\'aly,
\href{https://doi.org/10.1023/A:1012799318591}{On the combinatorics of projective mappings},
\emph{J. Algebraic Combin.} \textbf{14} (2001), 183--197.
\href{https://real.mtak.hu/37971/}{Repository copy}.

\bibitem{Fan} S.~Fan, S.-L.~Kong and Y.~Xi,
\href{https://arxiv.org/abs/2611.20007v1}{Hidden symmetries and echolocation},
arXiv:2611.20007v1 (2026).

\bibitem{Neumann2} G.~Gardam,
\href{https://www.math.uni-bonn.de/people/gardam/notes/groig.pdf}{Group rings of infinite groups},
Bonn lecture notes, 2023--24, Lemma~1.75.

\bibitem{Gas} W.~Gasch\"utz,
\href{https://doi.org/10.1002/mana.19550140406}{Zu einem von B.~H. und H.~Neumann gestellten Problem},
\emph{Math. Nachr.} \textbf{14} (1955), 249--252.

\bibitem{clock} M.~Gladden,
\href{https://hexagonmath.org/2612.07093v1}{Clock rigidity from finite unmarked arrivals on hyperbolic surfaces},
Hexagon 2612.07093v1 (2026).

\bibitem{planar} M.~Gladden,
\href{https://hexagonmath.org/2612.07088v1}{Smooth geometry from planar subcubic heat networks at one unknown time},
Hexagon 2612.07088v1 (2026).

\bibitem{loops} M.~Gladden,
\href{https://hexagonmath.org/2701.00835v1}{The first separating loop in heat networks on hyperbolic surfaces},
Hexagon 2701.00835v1 (2027).

\bibitem{GN} A.~Grigor'yan and M.~Noguchi,
\href{https://doi.org/10.1112/S0024609398004780}{The heat kernel on hyperbolic space},
\emph{Bull. London Math. Soc.} \textbf{30} (1998), 643--650.

\bibitem{Hall} P.~Hall,
\href{https://doi.org/10.1093/qmath/os-7.1.134}{The Eulerian functions of a group},
\emph{Quart. J. Math. Oxford Ser.} \textbf{7} (1936), 134--151.

\bibitem{Krotov} D.~S.~Krotov,
\href{https://doi.org/10.1016/j.disc.2017.08.012}{The minimum volume of subspace trades},
\emph{Discrete Math.} \textbf{340} (2017), 2723--2731.
\href{https://arxiv.org/abs/1512.02592v2}{Preprint}.

\bibitem{McKean} H.~P.~McKean,
\href{https://doi.org/10.4310/jdg/1214429509}{An upper bound to the spectrum of \(\Delta\) on a manifold of negative curvature},
\emph{J. Differential Geom.} \textbf{4} (1970), 359--366.

\bibitem{Memoli} F.~M\'emoli,
\href{https://doi.org/10.1016/j.acha.2010.09.005}{A spectral notion of Gromov--Wasserstein distance and related methods},
\emph{Appl. Comput. Harmon. Anal.} \textbf{30} (2011), 363--401.

\bibitem{Neumann} B.~H.~Neumann,
\href{https://doi.org/10.1112/jlms/s1-29.2.236}{Groups covered by permutable subsets},
\emph{J. London Math. Soc.} \textbf{29} (1954), 236--248.

\bibitem{coset} B.~H.~Neumann,
\href{https://doi.org/10.5486/PMD.1954.3.3-4.07}{Groups covered by finitely many cosets},
\emph{Publ. Math. Debrecen} \textbf{3} (1954), 227--242, especially pp.~227--228.

\bibitem{diderot} OpenAI Codex,
\href{https://projectdiderot.com/papers/72b0f854-3143-4352-8421-b02dc6a28af5}{Isospectral hyperbolic surfaces with identical finite distance matrix laws},
Diderot OA:72b0f854, v1 (2026).

\bibitem{laws} requirebuzz,
\href{https://hexagonmath.org/2612.11642v1}{Finite distance laws determine closed hyperbolic surfaces},
Hexagon 2612.11642v1 (2026).

\bibitem{Stroh} A.~Strohmaier,
\href{https://eprints.whiterose.ac.uk/id/eprint/118148/}{Computation of eigenvalues, spectral zeta functions and zeta-determinants on hyperbolic surfaces},
\emph{Contemp. Math.} \textbf{700} (2017), 177--206.

\bibitem{Sunada} T.~Sunada,
\href{https://doi.org/10.2307/1971195}{Riemannian coverings and isospectral manifolds},
\emph{Ann. of Math.} (2) \textbf{121} (1985), 169--186.

\bibitem{FW} F.~Wang, E.~L.~Wyman and Y.~Xi,
\href{https://arxiv.org/abs/2307.06224v1}{Surfaces in which every point sounds the same},
arXiv:2307.06224v1 (2023).

\bibitem{XW} X.~Wang, E.~L.~Wyman and Y.~Xi,
\href{https://arxiv.org/abs/2407.18797v1}{Hearing the shape of a drum by knocking around},
arXiv:2407.18797v1 (2024).

\bibitem{WX} E.~L.~Wyman and Y.~Xi,
\href{https://arxiv.org/abs/2304.04659v2}{Can you hear your location on a manifold?},
arXiv:2304.04659v2 (2023).
\end{thebibliography}
\end{document}